\pdftrailerid{}
\documentclass[11pt,reqno,a4paper]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools,microtype,booktabs}
\usepackage[dvipsnames]{xcolor}
\usepackage[unicode,colorlinks,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\hypersetup{pdftitle={Matchings of bounded deficiency in Steiner systems},
  pdfauthor={Emma Vine},pdfsubject={Design theory and asymptotic combinatorics},
  pdfkeywords={Steiner systems, matchings, partial parallel classes, asymptotic enumeration}}
\usepackage[capitalise,noabbrev]{cleveref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{question}[theorem]{Question}
\numberwithin{equation}{section}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{proposition}{Proposition}{Propositions}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{definition}{Definition}{Definitions}
\crefname{remark}{Remark}{Remarks}
\crefname{question}{Question}{Questions}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Prob}{\mathbb P}
\DeclareMathOperator{\E}{\mathbb E}

\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\ind}{\mathbf 1}
\newcommand{\ov}{\overline}
\newcommand{\eps}{\varepsilon}
\newcommand{\ii}{\mathrm i}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\op}{\mathrm{op}}
\newcommand{\pair}[2]{[#1,#2]}
\newcommand{\cB}{\mathcal B}
\newcommand{\cM}{\mathcal M}
\newcommand{\cU}{\mathcal U}
\newcommand{\cL}{\mathcal L}
\newcommand{\cN}{\mathcal N}
\newcommand{\cT}{\mathcal T}
\newcommand{\cP}{\mathcal P}
\newcommand{\cR}{\mathcal R}
\newcommand{\cE}{\mathcal E}
\newcommand{\hs}{h_*}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv\kern.1em #1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\allowdisplaybreaks[1]

\newcommand{\leanabstract}{The count and the existence of one such matching have been verified in Lean~4, the
results on families of matchings have not.}
\newcommand{\leanintro}{\Cref{thm:count,cor:size,cor:kelly} have been verified in Lean~4. \Cref{thm:robust,thm:packing,thm:families}
have not. Details are given at the end of the paper.}
\newcommand{\leansection}{%
\section*{Formal verification}
We used Lean 4.36.0 and Mathlib v4.36.0. The code is at \url{https://github.com/emmavine/asymptotic-combinatorics}, in the folder
\path{steiner-constant-deficiency/lean}. The names below are in the namespace \texttt{SteinerGeneral}. The file
\path{Challenge.lean} contains the three statements and all the definitions, and imports only Mathlib.
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Statement & Declaration & Scope \\
\midrule
\Cref{thm:count} & \texttt{enumeration} & As stated, for the point set \texttt{Fin n} \\
\Cref{cor:size} & \texttt{bounded\_deficiency} & As stated \\
\Cref{cor:kelly} & \texttt{linear\_matching} & In the form $n\le d(|\cM|+C)$ \\
\bottomrule
\end{tabular}
\end{center}
All three are proved for all integers $3\le t<d<2t$, without further hypotheses. A system is a set of $d$-element subsets of
\texttt{Fin n} such that every $t$-element set is contained in exactly one of them, and matchings are counted as sets of blocks.
The first statement reads as follows. For all $h_0,y_0\in\mathbb N$ and all real $\eps>0$ there is a number $N$ such that
for every $n\ge N$, every system, every set $Y$ of at most $y_0$ points and all $k,h\in\mathbb N$ with $dk+h+|Y|=n$ and
$2(d-t)^2+1\le h\le h_0$, the number of matchings of $k$ blocks disjoint from $Y$ differs from the expression in \cref{thm:count} by at most $\eps$
times this expression. Thus $N$ depends only on $t,d,h_0,y_0,\eps$. No value of $N$ is given. The proofs use only the standard axioms of Lean, namely propositional
extensionality, choice and the soundness of quotients.

The formal statements concern given systems. They do not assert that systems exist. It is checked in the same files that the
quadruples of distinct elements of $\mathbb F_2^m$ with sum zero form a system $S(3,4,2^m)$ for every $m$. For $d\ge t+2$ the
existence of systems with arbitrarily many points is Keevash's theorem~\cite{Keevash}, which is not formalized.

\emph{What is not formalized.} \Cref{thm:robust} on admissible laws, \cref{lem:below}, and everything in
\cref{sec:removal,sec:counting}, in particular \cref{thm:packing,thm:families}, are proved only in the text. The same holds for the values in
\cref{sec:numerics} and for the remarks, except that the estimates of \cref{rem:equal} are part of the formal proof. The lemmas in \cref{sec:directions,sec:number,sec:words,sec:exposure,sec:summation} are mostly stated here for admissible laws. Their formal counterparts concern
equal weights only and often have another form, and we do not give a correspondence for each of them.

\emph{What is reused.} The library written for this article has $38$ modules with $5564$ lines. Directly or indirectly, it imports $117$ modules
from the formalization of~\cite{Vine} and $109$ from that of~\cite{VineS}. Unchanged copies of them are included, so that the folder can be
checked on its own. In all there are $264$ modules with about $27\,100$ lines. All files have been compiled in a new folder. A script has checked
that the statements of \path{Challenge.lean} are those that are proved.

\emph{Differences between the two proofs.} The formal proof has the same main steps, for the law $p_0$. It differs from the text in the following points.
\begin{itemize}
\item In \cref{sec:contour} the function $f_\sigma$ is replaced by a multiple of $\tr\widehat M(x)^{2t+2}$. This avoids differentiating an
exponential, but the derivatives of the gradient are then no longer bounded and grow polynomially.
\item In \cref{sec:directions} there is no expansion near the constant function. The inequality
$\theta^r\le\theta^t+2\sqrt{2\tau}$ of \cref{rem:equal} shows that the inner product of two near-maximizers has modulus close to zero or to one,
and this replaces \cref{lem:stable} and parts (a) and (b) of \cref{lem:stationary}. The sum runs over a maximal set of directions with small inner products.
\item The number of directions is bounded by \cref{lem:few}, in the form $Cn^{r+1/(4r)}$, and the final sum is the one in \cref{rem:equal}, without logarithms.
\item In \cref{lem:pairnorm} equal weights give $\norm\Gamma^2\le1-\lambda^2$ directly, and $\Gamma=0$ for the constant direction.
\item In \cref{sec:words} the letters of $Y$ are first added to the word, which reduces the test to the full product over $X$. The inverse gamma variable is replaced by a
finite functional defined by falling factorials.
\end{itemize}
\Cref{lem:few}, the short proof of \cref{lem:pairnorm} and the choice of three places in \cref{lem:exposure} were found during the formalization for equal weights. The versions for admissible
laws given here were written afterwards and are not formalized.
}

\begin{document}
\title[Matchings of bounded deficiency in Steiner systems]{Matchings of bounded deficiency in Steiner systems}
\author{Emma Vine}
\email{emma.vine000@gmail.com}
\date{January 2, 2027}
\begin{abstract}
Fix integers $3\le t<d<2t$ and put $r=d-t$. We prove that every
sufficiently large Steiner system $S(t,d,n)$ has a family of disjoint
blocks leaving at most $2r^2+d$ points uncovered. This proves the
matching part of a conjecture of Kelly for these parameters. It is new for
$d\ge t+2$, where the best general bound we know of leaves $n^{1/2+o(1)}$
points. The case $d=t+1$ was proved in an earlier paper.
When the number $h=n-dk$ of uncovered points is bounded and at least
$2r^2+1$, the number of families of $k$ disjoint blocks is asymptotic to
$\frac{(n)_{dk}}{k!}\big(|\mathcal B|/(n)_d\big)^k$, uniformly over all
systems with block set $\mathcal B$. We deduce that every such system
contains $(1-o(1))D$ matchings, no two sharing a block, each leaving at
most $2r^2+d$ points, where $D$ is the number of blocks through a
point. We also determine, to within a factor $e^{o(|\mathcal B|)}$, the
number of families of $\lfloor\gamma D\rfloor$ such matchings for each
fixed $0<\gamma<1$. The proof reads the count as a coefficient, localizes
a Gaussian integral near certain stationary directions, and bounds the number
of these directions by contracting their tensor powers. \leanabstract
\end{abstract}
\maketitle
\section{Introduction}

A Steiner system $S(t,d,n)$ is a family $\cB$ of $d$-element subsets
(\emph{blocks}) of an $n$-element set $X$ such that every $t$-element
subset of $X$ lies in exactly one block. A \emph{matching}, or partial
parallel class, is a family of pairwise disjoint blocks. How many points
must a largest matching leave uncovered? For Steiner triple systems the
question goes back to Brouwer~\cite{Brouwer}. Kelly~\cite[Section~6.3,
Conjecture~A]{Kelly} asks it for all parameters. In our notation, in which $d$ is the size of the
blocks, his conjecture is that for every $d$ there is a constant $C\ge0$ such that, for all
$n$ and all $t\in\{1,\dots,d\}$, every $S(t,d,n)$
\begin{enumerate}
\item[(i)] has a matching with at least $n/d-C$ blocks, and
\item[(ii)] has chromatic index at most $\binom{n+C}{t-1}/\binom{d-1}{t-1}$,
\end{enumerate}
where the chromatic index is the least number of matchings into which
$\cB$ can be partitioned. We call (i) the matching part. As noted in~\cite{Kelly}, it follows from (ii), and it was known
for $t=1$, for $t=d$, by Baranyai's theorem, and for $(t,d)=(2,3)$, by a theorem of Montgomery~\cite{Mont}.
We prove it when $3\le t<d<2t$. For $d=t+1$ this was done in an earlier paper~\cite{VineS}.

\subsection{Results}
Throughout the paper
\[
   3\le t<d<2t\ \text{ are fixed},\qquad r=d-t,\qquad \hs=2r^2+1 .
\]
Thus $1\le r\le t-1$ and $d\ge4$. Write $(a)_b=a(a-1)\cdots(a-b+1)$.
A uniformly random $d$-subset of $X$ is a block with probability
$d!\,|\cB|/(n)_d$, and there are $(n)_{dk}/(k!\,(d!)^k)$ families of $k$
disjoint $d$-subsets. The next theorem says that the product of these
numbers, which would be the expected count if the blocks were placed at
random, is asymptotically correct in every system.

\begin{theorem}\label{thm:count}
Fix $h_0\ge\hs$ and $y_0\ge0$. As $n\to\infty$, uniformly over all systems
$S(t,d,n)$ with point set $X$ and block set $\cB$, all $Y\subseteq X$ with
$|Y|\le y_0$, and all $k\ge0$ for which $h=n-|Y|-dk$ satisfies
$\hs\le h\le h_0$, the number of matchings of $k$ blocks disjoint from $Y$ is
\[
   (1+o(1))\,\frac{(n-|Y|)_{dk}}{k!}\left(\frac{|\cB|}{(n)_d}\right)^{k}.
\]
\end{theorem}

Exactly one $h\in[\hs,\hs+d-1]$ is congruent to $n$ modulo $d$. Taking
$Y=\varnothing$ we obtain the following.

\begin{corollary}\label[corollary]{cor:size}
Every sufficiently large $S(t,d,n)$ has a matching leaving at most
$2(d-t)^2+d$ points uncovered.
\end{corollary}

\begin{corollary}\label[corollary]{cor:kelly}
For all $3\le t<d<2t$ there is a constant $C$ such that every $S(t,d,n)$ has
a matching with at least $n/d-C$ blocks.
\end{corollary}
\begin{proof}
For $n\ge n_0$ use \cref{cor:size}. If $n<n_0$, the empty matching suffices
once $C\ge n_0/d$.
\end{proof}

For a given $d$ there are finitely many $t$, so that $C$ can be chosen to depend only on $d$, as in the conjecture.
Thus \cref{cor:kelly} is the matching part of Conjecture~A for all fixed $t$ and block sizes $d$ with $3\le t<d<2t$. It is
new for $d\ge t+2$. For $d=t+1$ it was proved in~\cite{VineS}, with fewer uncovered points.

For example, in the spherical geometries $S(3,5,4^e+1)$ we have $r=2$ and
$\hs=9$. Since $4^e+1$ is $0$ or $2$ modulo $5$, for large $e$ there are
matchings leaving $10$ points if $e$ is odd and $12$ if $e$ is even.
\Cref{thm:count} assumes that a system is given. For fixed $t,d$ the
systems exist for every large $n$ satisfying the usual divisibility
conditions, by a theorem of Keevash~\cite{Keevash}.

Let
\[
   D=\binom{n-1}{t-1}\Big/\binom{d-1}{t-1}=\frac{d\,|\cB|}{n}
\]
be the number of blocks through a point. A partition of $\cB$ into matchings
has at least $D$ classes. The second theorem finds almost that many disjoint
matchings, each leaving a bounded number of points.

\begin{theorem}\label{thm:packing}
As $n\to\infty$, every $S(t,d,n)$ contains $(1-o(1))D$ matchings, no two of
which have a common block, each leaving at most $2(d-t)^2+d$ points
uncovered. The error is uniform over the systems.
\end{theorem}

In fact all these matchings may be given the same size $k=(n-h)/d$, where
$h\equiv n\pmod d$ and $\hs\le h\le\hs+d-1$. They cover a proportion
$1-o(1)$ of the blocks. We also count such families.

\begin{theorem}\label{thm:families}
Fix $0<\gamma<1$. Let $k=(n-h)/d$, where $h\equiv n\pmod d$ and
$\hs\le h\le\hs+d-1$. For a given $S(t,d,n)$ let $\cN$ be the number of
unordered families of $\lfloor\gamma D\rfloor$ matchings with $k$ blocks each,
no two having a common block. Uniformly over the systems,
\[
  \frac{\log\cN}{|\cB|}
     =\gamma\log D-d\gamma-(1-\gamma)\log(1-\gamma)+o(1)
     \qquad(n\to\infty).
\]
\end{theorem}

\subsection{What was known}
For triple systems, Brouwer~\cite{Brouwer} conjectured that there is always a matching with at least $(n-4)/3$ blocks. Montgomery~\cite[Theorem~1.6]{Mont}
proved this for all large $n$, after a long line
of work. When $t=d-1\ge3$ the earlier paper~\cite{VineS} shows that every large system has a matching with
$\lfloor n/d\rfloor$ blocks if $n\bmod d\ge2$ and with
$\lfloor n/d\rfloor-1$ blocks otherwise. It also proves \cref{thm:count} for
$d=t+1$, without an upper bound on $h$, and treats two uncovered points, which the present
paper does not. So \cref{thm:count,cor:size,cor:kelly} are new only for $d\ge t+2$.

For the other parameters the best general bounds come from nibble methods.
Kang, K\"uhn, Methuku and Osthus~\cite[Corollary~1.5]{KKMO} leave at most
$n^{(d-2)/(d-1)-\eta}$ points for some fixed $\eta>0$, if $d\ge4$. Gould and
Kelly~\cite[Theorem~1.14(i)]{GK} leave at most $n^{1/2+\eps}$ points for each fixed
$\eps>0$ when $t\ge(d+1)/2$, which is precisely our range $d<2t$. For
$t<(d+1)/2$ their exponent is $(d-t)/(d-1)+\eps$.

Concerning decompositions, Pippenger and Spencer~\cite{PS} showed that
$\cB$ can be partitioned into $(1+o(1))D$ matchings. Gould and
Kelly~\cite[Theorem~1.14(ii)]{GK} replace $o(1)$ by a negative power of $n$. In such a partition all but $o(D)$ classes leave $o(n)$ points
each. In \cref{thm:packing} the number of points left is bounded.

For random systems
much more is known. Hou and Zhang~\cite[Theorem~1.1]{HZ} prove that for
$2\le t<d<2t$ and admissible $n$ divisible by $d$, a uniformly random
$S(t,d,n)$ can with high probability be partitioned into perfect matchings,
and they estimate the number of partitions. Their proof uses a deterministic criterion. One of its
hypotheses, \cite[Definition~2.1 and (H4)]{HZ}, asks for many pairs of matchings which cover the same points except
that one covers $x$ and the other $y$, for all $x\ne y$.
This does not hold in every system. It fails for the system
$S(3,4,2^m)$ whose blocks are the quadruples of distinct elements of
$\mathbb F_2^m$ with sum zero. There the points covered by a matching always
have sum zero, so that no exchange can replace a single covered point by
another one. For random triple
systems see also Ferber and Kwan~\cite{FK}, who found $(1/2-o(1))n$ disjoint perfect matchings with high probability for $n\equiv3\pmod 6$, and Bao, Chen and Fan~\cite{BCF}.

For counting, Tang and Zhao~\cite[Theorem~1.2]{TZ} show that the number of matchings with $\lfloor n/3\rfloor-1$ blocks in a large
triple system is $\big((1\pm n^{-c})n/(2e^2)\big)^{\lfloor n/3\rfloor}$ for a constant $c>0$. The upper bound in \cref{thm:families}
follows from a theorem of Dai, Divoux and Kelly~\cite[Theorem~1.2]{DDK}. We
include a short entropy proof. The lower bound for every system is the
new part.

\subsection{What the colouring part would need}
Part (ii) of Conjecture~A asks for a partition into $D+O_d(D/n)$ matchings.
In such a partition the average number of uncovered points is bounded, as Kelly remarks, so
\cref{thm:packing} may be viewed as an approximate form of it. It does not
prove it. Our matchings omit a proportion of the blocks that tends to zero, and we
have no better bound for the number of colours needed on the remaining
blocks than the general ones above. To prove (ii) along these lines one
would have to continue the process of \cref{sec:removal} far beyond a fixed
proportion of the blocks, and then to colour the last ones with
$O(D/n)$ colours to spare.

\subsection{The idea of the proof}\label{sec:idea}
Normalize functions on $X$ by the uniform probability. Let $p_0$ be the law
of a random ordered block, completed on the tuples with a repeated
coordinate so that any $t$ coordinates become independent and uniform. The
polynomials
\[
  F(f)=\E_{p_0}f(x_1)\cdots f(x_d),\qquad L(f)=\E f
\]
are such that the squarefree coefficient of $F^kL^h$ is, up to an explicit
factor, the number of matchings with $k$ blocks. This coefficient is a
Gaussian integral over $\C^n$ of $F^kL^h$ against the polynomial
$Q=\prod_xf(x)$. Since $F$ has maximum one on the unit sphere, attained at
the constant function $f=1$, one expects the integral to concentrate there.
The prediction in \cref{thm:count} is the contribution of this function.

There are two difficulties. First, taking absolute values in the integral
loses an exponential factor. As in~\cite{VineS}, we deform the contour in
the conjugate variables. This requires a flattening of the tensor $F$ that
is bounded in the two natural ways. If $t=d-1$ one may isolate one
coordinate. If $r\ge2$ this flattening has norm at least of order
$n^{(r-1)/2}$. Instead we isolate one coordinate and divide the others into
groups of $r$ and $t-1$. The two bounds needed then involve the partitions
$r\,|\,t$ and $(r+1)\,|\,(t-1)$ of the coordinates, whose parts have size at
most $t$ because $d<2t$.

Secondly, $F$ may have many other near-maximizers. Each of them is
close to a critical point of $|F|$ on the sphere, called a direction below.
In the system on $\mathbb F_2^m$ above every character of the group is a
direction, with value nearly one.
A direction $u$ with $F(u)=1-\tau$ turns out to contribute
\begin{equation}\label{eq:heur}
    O\big(e^{-cn\tau}(n^{-1/2}+|\E u|)^h\big),
\end{equation}
one factor for each uncovered point. So only directions with
$\tau=O(\log n/n)$ matter. On such a direction the product of the values
of $u$ over a random block is close to one. Splitting the block into $r$
and $t$ points, which are separately independent, gives
$|\E u|^r\le|\E u|^t+o(1)$, and quantitatively
\[
    |\E u|\le C\Big(\frac{\log^2n}{n}\Big)^{1/(2r)} .
\]
The same bound holds for the inner product of two directions. This is
too weak to bound the number of directions by orthogonality. Instead we
use long tensor products of copies of $u$ and $\ov u$. Conditional expectation
under $p_0$ provides a contraction from functions of many variables to functions on $X^r$,
the same for all directions, which almost preserves the norm of such a product when $F(u)$ is
close to one. The long products of different directions are almost orthogonal, while the functions
on $X^r$ form a space of dimension $n^r$. Hence there are at most
$(1+o(1))n^r$ directions that matter.

\subsection{Where \texorpdfstring{$2r^2+1$}{the threshold} comes from}
\label{sec:threshold}
Summing \eqref{eq:heur} over $n^r$ directions gives
$n^{r-h/(2r)+o(1)}$. This tends to zero exactly when $h>2r^2$. We do not
believe that this is the truth. If $|\E u|$ were always at most $n^{-1/2+o(1)}$,
the same sum would only require $h\ge2r+1$, which for $r=1$ is the value
three of~\cite{VineS}. We do not know any large system in which $2r^2$
points cannot be left uncovered for a reason other than
divisibility.

\subsection{Organization}
\Cref{sec:contour} contains the contour argument.
\Cref{sec:laws} sets up the coefficient and states a more general theorem,
\cref{thm:robust}, for weighted subfamilies of $\cB$ whose statistics are close to
those of $\cB$. \Cref{thm:count} is its simplest case, and the general one
is needed for \cref{thm:packing}, together with the cruder bound of \cref{lem:below}. \Cref{sec:directions,sec:number} study
the directions. \Cref{sec:words,sec:exposure,sec:summation} bound the
contribution of each direction. \Cref{sec:removal} proves
\cref{thm:packing} by removing random matchings one after the other, and
\cref{sec:counting} proves \cref{thm:families}. The general scheme, in
particular the contour argument, the formula for a word and the average over
orders of revelation, extends that of~\cite{VineS}. We give complete proofs, since
almost every step changes when $r\ge2$ or when the law of the blocks is not exactly uniform. We end with a few
numerical values and questions.

\leanintro

\subsection*{Conventions}
$X$ carries the uniform probability measure, $\E f=n^{-1}\sum_xf(x)$, and
$L^2(X)$ is the space of complex functions with
$\ip fg=\E\ov fg$ and norm $\norm\cdot$. Likewise $X^j$ carries the uniform
probability $U_j$, and we write $U=U_d$. Expectation under another law $p$
is written $\E_p$. A \emph{letter} is an element of $X$. We put
$\rho_n=(\log n)^2/n$ and take $n\ge3$. The letters $c,C$ denote positive constants, which
may change from line to line and depend only on parameters specified in each
section.

\section{Localization of a Gaussian integral}\label{sec:contour}

Let $V$ be a complex Hilbert space of finite dimension $n$, with orthonormal
basis $e_1,\dots,e_n$ and coordinates $z_i$. For homogeneous
polynomials $P,Q$ of degree $s$ on $V$, with coefficients $P_\nu,Q_\nu$ in these
coordinates, put
\begin{equation}\label{eq:pairing}
  \pair PQ=\frac1{s!}\sum_{|\nu|=s}\nu!\,P_\nu\ov{Q_\nu}
          =\frac1{s!\,\pi^n}\int_VP(z)\ov{Q(z)}e^{-\norm z^2}\,dz .
\end{equation}
The second equality follows by integrating monomials one variable at a time.
It shows that the pairing is invariant under unitary maps, hence
independent of the basis.

Let $T$ be a symmetric $d$-linear form on $V$ and $F(z)=T(z,\dots,z)$. We
suppose that there are a linear map $M$ from $V$ to the complex
$n_1\times n_2$ matrices and a constant $K\ge1$ with
\begin{gather}
  \sum_iM(e_i)M(e_i)^*\le K^2I,\qquad
  \sum_iM(e_i)^*M(e_i)\le K^2I,                           \label{eq:cuts}\\
  |T(z_1,\dots,z_d)|\le\norm{M(z_1)}_\op\,\norm{z_2}\cdots\norm{z_d}.
                                                          \label{eq:slot}
\end{gather}
By Cauchy--Schwarz the second inequality in \eqref{eq:cuts} gives
$\norm{M(z)}_\op\le K\norm z$, so that
\begin{equation}\label{eq:multi}
   |T(z_1,\dots,z_d)|\le K\norm{z_1}\cdots\norm{z_d}.
\end{equation}

\subsection{A convex function with a small Laplacian}
For $\sigma>0$ define, with $\Delta=n_1+n_2$,
\[
  \widehat M(x)=\begin{pmatrix}0&M(x)\\M(x)^*&0\end{pmatrix},\qquad
  f_\sigma(x)=\frac1\sigma\log\Big(\frac1\Delta\tr e^{\sigma\widehat M(x)}\Big).
\]

\begin{lemma}\label[lemma]{lem:potential}
The function $f=f_\sigma$ is smooth and convex on the real vector space
underlying $V$, $f(0)=0$, and for all $x$
\begin{equation}\label{eq:potential}
  \norm{M(x)}_\op-\frac{\log\Delta}\sigma\le f(x)\le\norm{M(x)}_\op,\qquad
  f(x)\ge0,\qquad
  \tr_\R\nabla^2f(x)\le2\sigma K^2 .
\end{equation}
All derivatives of $f$ of order at least one are bounded on $V$.
\end{lemma}
\begin{proof}
The matrix $\widehat M(x)$ is Hermitian, real-linear in $x$, and its spectrum is
symmetric about zero with largest element $\norm{M(x)}_\op$. This gives the
first two bounds, and $f\ge0$ since the trace is a sum of hyperbolic cosines.

Put $\omega=e^{\sigma\widehat M(x)}/\tr e^{\sigma\widehat M(x)}$ and
$J=\widehat M(y)$. Differentiating the exponential series,
\[
  \frac{d}{ds}e^{\sigma\widehat M(x+sy)}\Big|_{s=0}
   =\sigma\int_0^1e^{v\sigma\widehat M(x)}Je^{(1-v)\sigma\widehat M(x)}\,dv ,
\]
so the first derivative of $f$ in direction $y$ is $\tr(\omega J)$ and the second is
\[
  \sigma\Big(\int_0^1\tr(\omega^vJ\omega^{1-v}J)\,dv-(\tr\omega J)^2\Big).
\]
In an eigenbasis of $\omega$, with eigenvalues $\omega_i$, the integrand is
$\sum_{i,j}\omega_i^v\omega_j^{1-v}|J_{ij}|^2$. Its diagonal part minus
$(\sum_i\omega_iJ_{ii})^2$ is a variance, and the other terms are nonnegative.
This proves convexity. By $\omega_i^v\omega_j^{1-v}\le
v\omega_i+(1-v)\omega_j$ the integrand is at most $\tr(\omega J^2)$.
For $y=e_i$ and for $y=\ii e_i$ the matrix $J^2$ is block diagonal with
blocks $M(e_i)M(e_i)^*$ and $M(e_i)^*M(e_i)$. Summing over these $2n$
directions and using \eqref{eq:cuts} gives
$\tr_\R\nabla^2f\le\sigma\tr(\omega\cdot2K^2I)=2\sigma K^2$.

For the last assertion, the $j$th derivative of
$\tr e^{\sigma\widehat M}$ in given directions, divided by
$\tr e^{\sigma\widehat M}$, is a combination of integrals over
$v_0+\dots+v_j=1$ of $\tr(\omega^{v_0}J_1\omega^{v_1}\cdots J_j\omega^{v_j})$. By
H\"older's inequality for Schatten norms these are at most
$\prod_i\norm{J_i}_\op$ in modulus. The derivatives of the logarithm are polynomials
in such quotients.
\end{proof}

\subsection{The localization lemma}
\begin{lemma}\label[lemma]{lem:contour}
Fix $d\ge2$, $A\ge0$, $K,C_0\ge1$ and $0<\delta<1$. There are
$c>0$ and $k_0$, depending only on these numbers, with the following property.
Let $k\ge k_0$, $0\le a\le A$ and $s=dk+a$. Let $V,T,M,F$ be as above with
\[
   n\le C_0k,\qquad \log\Delta\le C_0\log k,\qquad
   \sup_{\norm z=1}|F(z)|\le1 .
\]
Let $\Psi$ be homogeneous of degree $a$ with $|\Psi|\le1$ on the unit sphere. Let $P$ be
homogeneous of degree $s$ and $\Pi\ge0$ with
\begin{equation}\label{eq:testhyp}
   |P(z)|\le\Pi\quad(\norm z=1),\qquad
   |P(z)|\le\Pi e^{-\delta k}\quad(\norm z=1,\ |F(z)|\ge1-\delta).
\end{equation}
Then $|\pair{F^k\Psi}P|\le\Pi e^{-ck}$.
\end{lemma}

\begin{proof}
By homogeneity we may take $\Pi=1$. In this proof $c,C$ depend only on
$d,A,K,C_0,\delta$, and $k$ is taken sufficiently large in terms of these. Put
\[
  \eta=k^{-1/(4d+10)},\quad s_0=\eta^2,\quad
  \sigma=k^{-1/2}\eta^{-d-2},\quad b=k^{1/2}\eta^{-d-2},\quad f=f_\sigma .
\]

\emph{The new contour.}
For $z\in V$ let $x=x(z)$ be the minimizer of
$y\mapsto\frac12\norm{z-y}^2+bf(y)$. It exists and is unique since the
function is coercive and strictly convex. Put
\[
   p=z-x=b\nabla f(x),\qquad w=s_0z+p .
\]
Since $y\mapsto y+b\nabla f(y)$ has derivative $I+b\nabla^2f\ge I$, it
is a diffeomorphism and $x$ is smooth in $z$.
By convexity and $f\ge0=f(0)$ we have
$\Re\ip xp\ge b(f(x)-f(0))\ge0$. Hence
\begin{equation}\label{eq:prox}
   \Re\ip zp\ge\norm p^2,\qquad \norm x,\norm p\le\norm z .
\end{equation}
For the norm of $x$ use $\norm x^2=\norm z^2-2\Re\ip zp+\norm p^2$.
With $H=b\nabla^2f(x)$, the real derivative of $p$ is
$Dp=I-(I+H)^{-1}$, a symmetric operator with $0\le Dp\le H$.

Since $\ov{P(w)}$ is a polynomial in $\ov w$, we can replace $\ov z$
by $\ov w$ in \eqref{eq:pairing}, as follows:
\begin{equation}\label{eq:newcontour}
  \pair{F^k\Psi}P=\frac1{s!\,\pi^n}\int_VF(z)^k\Psi(z)\ov{P(w)}\,
     e^{-\sum_iz_i\ov{w_i}}\,
     \det\big(\partial_{\ov z_j}\ov{w_i}\big)\,dz .
\end{equation}
To prove this, put $W^\theta=(1-\theta)\ov z+\theta\ov w$ for $0\le\theta\le1$ and let
\[
   \Phi(z,W)=F(z)^k\Psi(z)\ov{P(\ov W)}e^{-\sum_iz_iW_i},
\]
which is holomorphic in $z$ and in $W$. Let
$A^\theta=(\partial_{\ov z_j}W^\theta_i)_{i,j}$ and let $J_j$ be the
determinant of $A^\theta$ with its $j$th column replaced by
$\partial_\theta W^\theta$. We claim
\begin{equation}\label{eq:exact}
   \partial_\theta\big(\Phi(z,W^\theta)\det A^\theta\big)
     =\sum_j\partial_{\ov z_j}\big(\Phi(z,W^\theta)J_j\big).
\end{equation}
By Cramer's rule $\sum_jA^\theta_{ij}J_j=(\det A^\theta)\partial_\theta
W^\theta_i$, so the terms in which $\Phi$ is differentiated agree. In
$\sum_j\partial_{\ov z_j}J_j$, differentiating the $j$th column gives
$\partial_\theta\det A^\theta$. Differentiating the column $l\ne j$ gives the
determinant with $\partial_\theta W^\theta$ in column $j$ and
$\partial_{\ov z_j}\partial_{\ov z_l}W^\theta$ in column $l$, which is the negative
of the one with $j$ and $l$ exchanged. These terms cancel, and
\eqref{eq:exact} follows. By \eqref{eq:prox}, for $s_0<1$,
\[
  \Re\sum_iz_iW^\theta_i=(1-\theta)\norm z^2
     +\theta(s_0\norm z^2+\Re\ip pz)\ge s_0\norm z^2 .
\]
For fixed $n,k$ the functions $W^\theta$ and $\partial_\theta W^\theta$ grow at
most linearly in $z$, and their first and second derivatives in $z$ are
bounded. For the second derivatives, differentiate $x+b\nabla f(x)=z$
twice and use \cref{lem:potential}. So both sides of \eqref{eq:exact}
decay like a Gaussian, the integral of the right side over $V$ vanishes, and
the integral of $\Phi\det A^\theta$ does not depend on $\theta$. At $\theta=0$ it is
the integral in \eqref{eq:pairing} and at $\theta=1$ the one in
\eqref{eq:newcontour}.

\emph{The determinant.}
Let $J_0$ be multiplication by $\ii$. The complex-linear part of $Dp$ is
$S=\frac12(Dp+J_0^{-1}Dp\,J_0)$. It is Hermitian and positive
semidefinite, and its complex trace is
$\frac12\tr_\R S=\frac12\tr_\R Dp\le\frac12\tr_\R H\le b\sigma K^2$ by
\eqref{eq:potential}. The matrix in \eqref{eq:newcontour} is the complex conjugate
of that of $s_0I+S$. Applying $1+v\le e^v$ to the eigenvalues gives
\begin{equation}\label{eq:det}
  0\le\det\big(\partial_{\ov z_j}\ov{w_i}\big)
   \le s_0^n\exp(K^2b\sigma/s_0)=s_0^n\exp(K^2\eta^{-2d-6})=s_0^ne^{o(k)},
\end{equation}
since $(2d+6)/(4d+10)<1$.

\emph{Comparing $z$ and $p$.} Put
\[
  \varrho=\frac{\eta\norm z}{\sqrt k},\qquad v=\frac p{\sqrt k},\qquad
  \mu=\norm v .
\]
The minimum is at most the value $\frac12\norm z^2$ at $y=0$, so
$bf(x)\le\frac12\norm z^2$. With \eqref{eq:potential} and $\eta^2\log\Delta=O(1)$,
\[
  \norm{M(x)}_\op\le\frac{\norm z^2}{2b}+\frac{\log\Delta}\sigma
     \le C\sqrt k\,\eta^d(1+\varrho^2).
\]
Replace the $d$ arguments of $T(z,\dots,z)$ one after the other by $p=z-x$.
Each difference has $x$ in one place, and the other arguments have norm at most
$\norm z=\sqrt k\varrho/\eta$. By \eqref{eq:slot},
\begin{equation}\label{eq:telescope}
  |k^{-d/2}F(z)-F(v)|\le C\eta(1+\varrho)^{d+1},\qquad
  \norm{k^{-1/2}w-v}=\eta\varrho .
\end{equation}

\emph{The radial estimate.}
Let $d\mu_0=(s_0/\pi)^ne^{-s_0\norm z^2}dz$, a probability measure, for
which $s_0\norm z^2=k\varrho^2$. By \eqref{eq:prox} the exponential in
\eqref{eq:newcontour} has modulus at most $e^{-s_0\norm z^2-k\mu^2}$. For $w\ne0$ let
$\hat w=w/\norm w$, so that $|P(w)|=\norm w^s|P(\hat w)|$, and if $w=0$
the integrand vanishes. Moreover
$k^s/s!\le k^{dk+a}/((dk)!\,(dk)^a)\le(e/d)^{dk}$ by $(dk)!\ge(dk/e)^{dk}$.
Collecting these facts,
\begin{equation}\label{eq:radial}
 |\pair{F^k\Psi}P|\le e^{o(k)}\int|P(\hat w)|
   \Big(\frac\varrho\eta\Big)^a(\mu+\eta\varrho)^a\,\mathsf b(z)^k\,d\mu_0,
\end{equation}
where
\[
 \mathsf b(z)=\Big(\frac ed\Big)^de^{-\mu^2}
    \big(|F(v)|+C\eta(1+\varrho)^{d+1}\big)(\mu+\eta\varrho)^d .
\]
Since $\mu\le\varrho/\eta$, the factor outside $\mathsf b^k$ is at most
$C\eta^{-2A}(1+\varrho)^{2A}$, where $\eta^{-2A}=e^{o(k)}$.

\emph{Large $\varrho$.} As $|F(v)|\le\mu^d$ and $e^{-\mu^2}$ bounds
every power of $\mu$, we have $\mathsf b\le C(1+\varrho)^{2d+1}$. Also
$\int e^{k\varrho^2/2}d\mu_0=2^n\le2^{C_0k}$. Choose a constant $\varrho_0$
such that
\[
  \log C+(2d+1+2A)\log(1+\varrho)+C_0\log2\le\tfrac12\varrho^2-1
  \qquad(\varrho\ge\varrho_0).
\]
Then the part $\varrho\ge\varrho_0$ of \eqref{eq:radial} is at most $e^{-k+o(k)}$.

\emph{Bounded $\varrho$.} For $\varrho\le\varrho_0$, uniformly in $\mu\ge0$,
\[
  \mathsf b\le\Big(\frac ed\Big)^de^{-\mu^2}\mu^{d}|F(v)|+C\eta
   \le g(\mu)+C\eta,\qquad g(\mu)=\Big(\frac ed\Big)^d\mu^{2d}e^{-\mu^2}.
\]
The function $g$ has maximum one, attained only at $\mu=\sqrt d$. If
$\mu\notin[\frac12\sqrt d,2\sqrt d]$ then $\mathsf b\le1-c$. Suppose $\mu$ lies in this
interval. If $|F(v/\mu)|\le1-\delta/2$ then
$\mathsf b\le1-\delta/2+C\eta$. Otherwise we have
$\norm{\hat w-v/\mu}\le2\norm{k^{-1/2}w-v}/\mu\le C\eta$, and by
\eqref{eq:multi}
\[
   |F(\hat w)|\ge1-\delta/2-CdK\eta\ge1-\delta .
\]
So $|P(\hat w)|\le e^{-\delta k}$ by \eqref{eq:testhyp}, while
$\mathsf b^k\le(1+C\eta)^k=e^{o(k)}$. In all cases the integrand in
\eqref{eq:radial} is at most $e^{-ck+o(k)}$. This proves the lemma.
\end{proof}

\section{The coefficient and the general theorem}\label{sec:laws}

\subsection{Completed laws}
Fix a system $S(t,d,n)$ with block set $\cB$. Let
$w=(w_e)_{e\in\cB}$ be nonnegative weights, not all zero, and
$|w|=\sum_ew_e$. Choose a block $e$ with probability $w_e/|w|$ and then
one of its $d!$ orderings uniformly. This defines a law $q$ on $X^d$. Let $I$ be the set
of $d$-tuples with distinct coordinates and $c_n=(n)_d/n^d=U(I)$. Put
\begin{equation}\label{eq:complete}
     p=c_nq+\ind_{I^c}U .
\end{equation}
This is a symmetric probability law on $X^d$. Write $q_0,p_0$ for the laws
obtained when all weights are equal to one.

\begin{lemma}\label[lemma]{lem:marginals}
Any $t$ coordinates of $p_0$ are independent and uniform. If
$x\in X^l$ has a repeated coordinate, $1\le l\le d$, then for every $p$ as in
\eqref{eq:complete} the first $l$ coordinates of $p$ are equal to $x$
with probability $n^{-l}$.
\end{lemma}
\begin{proof}
Each ordered $t$-tuple of distinct letters extends to the same number of ordered
blocks. So the first $t$ coordinates of $q_0$ are uniform on the
tuples of distinct letters, like those of $U$ conditioned on $I$. Hence
$c_nq_0$ and $\ind_IU$ have the same marginal there, and adding
$\ind_{I^c}U$ gives the first claim. For the second, every extension of
$x$ lies in $I^c$, where $p=U$.
\end{proof}

We will use systems from which many blocks have been removed, and weights. The
following definition collects what is needed.

\begin{definition}\label[definition]{def:adm}
Let $K,B\ge1$ and $0\le\delta\le1$. The law $p$ in \eqref{eq:complete} is
\emph{$(K,B,\delta)$-admissible} if the following conditions hold.
\begin{enumerate}
\item[(P1)] Each coordinate of $p$ is uniform on $X$.
\item[(P2)] $p\le Kp_0$ pointwise.
\item[(P3)] The density $g$ of two coordinates of $p$ with respect to
  $U_2$ satisfies $|g-1|\le\delta$ on $X^2$.
\item[(P4)] $\big|\E_p\prod_if(x_i)-\E_{p_0}\prod_if(x_i)\big|\le\delta$ for every
  $f\colon X\to\C$ with $|f|\le1$.
\item[(P5)] For every $z\colon X\to\C$ with $|z|=1$,
\[
  \E_{p_0}\Big|\prod_iz(x_i)-1\Big|^2\le
   B\Big(\E_p\Big|\prod_iz(x_i)-1\Big|^2+\rho_n\Big).
\]
\end{enumerate}
\end{definition}

The law $p_0$ itself is $(1,1,0)$-admissible. In (P4) the error is a constant, while (P5) compares very small
quantities, up to a constant factor. It is used to transfer to $p_0$ that a phase
function almost satisfies $\prod_iz(x_i)=1$ on the blocks, because exact
independence of $t$ coordinates is available only for $p_0$. By (P2) and
\cref{lem:marginals}, for an admissible $p$ the law of any $j\le t$ coordinates
has density at most $K$ with respect to $U_j$. By (P1), conditionally on one coordinate
the law of any $j\le t-1$ other coordinates also has density at most $K$.
Finally, \cref{lem:marginals} gives $g(x,x)=1$.

\subsection{The coefficient}
Let $V=L^2(X)$, with the orthonormal basis $\sqrt n\,\ind_{\{x\}}$ and
coordinates $z_x=f(x)/\sqrt n$. For an admissible $p$ define
\begin{gather*}
  T(f_1,\dots,f_d)=\E_p\prod_{i=1}^df_i(x_i),\qquad
  F(f)=T(f,\dots,f),\qquad L(f)=\E f,\\
  Q_Y(f)=\prod_{x\notin Y}f(x)\qquad(Y\subseteq X).
\end{gather*}

\begin{lemma}\label[lemma]{lem:coefficient}
Let $Y\subseteq X$ and $s=n-|Y|=dk+h$ with $k,h\ge0$. Let
$M_k(w;Y)$ be the sum of $\prod_{e\in\cM}w_e$ over the matchings $\cM$ with $k$
blocks, all disjoint from $Y$. Then
\begin{equation}\label{eq:W}
  W(Y,h):=\frac{k!\,M_k(w;Y)}{(s)_{dk}}\Big(\frac{(n)_d}{|w|}\Big)^k
   =\pair{F^kL^h}{Q_Y}.
\end{equation}
\end{lemma}
\begin{proof}
In the coordinates $z_x$ we have $L=n^{-1/2}\sum_xz_x$, and the coefficient in
$F$ of the monomial of a block $e$ is $n^{d/2}c_nw_e/|w|$. Since $Q_Y=n^{s/2}\prod_{x\notin Y}z_x$
is squarefree, tuples with repeated coordinates do not matter. The coefficient of
$\prod_{x\notin Y}z_x$ in $F^kL^h$ is
\[
  k!\,M_k(w;Y)\Big(\frac{n^{d/2}c_n}{|w|}\Big)^kh!\,n^{-h/2}.
\]
Multiply by $n^{s/2}/s!$ and use $c_nn^d=(n)_d$ and $s=dk+h$.
\end{proof}

For unit weights, $W(Y,h)$ is the number of matchings in \cref{thm:count}
divided by the prediction. So \cref{thm:count} is the case
$p=p_0$, $\delta=0$, $K=B=1$ of the following result.

\begin{theorem}\label{thm:robust}
Let $K,B\ge1$, $h_0\ge\hs$ and $y_0\ge0$. There are $\delta_0>0$, $C$, $n_0$
and a sequence $e_n\to0$, depending only on $t,d,K,B,h_0,y_0$, such that
the following holds for every system $S(t,d,n)$ with $n\ge n_0$, every weight $w$
whose law $p$ is $(K,B,\delta)$-admissible with $\delta\le\delta_0$, and every
$Y\subseteq X$ with $|Y|\le y_0$. If $h=n-|Y|-dk$ with an integer $k\ge0$ and
$\hs\le h\le h_0$, then
\[
      |W(Y,h)-1|\le C\delta+e_n .
\]
\end{theorem}

The uniformity of $\delta_0$, $C$ and $e_n$ over all admissible laws will be essential
in \cref{sec:removal}. \Cref{sec:directions,sec:number,sec:words,sec:exposure,%
sec:summation} prove this theorem. \emph{In these sections constants $c,C$
depend only on $t,d,K,B,h_0,y_0$}, which we call the data, and $p$ is an
admissible law. We also say that a bound holds for $\delta$ small if it holds when $\delta\le c$.

\subsection{The good flattening}
We check the assumptions of \cref{sec:contour} for $T$. Let
$\eps_x=\sqrt n\,\ind_{\{x\}}$ and for $f\in V$ let $M(f)$ be the
matrix with rows indexed by $X^r$ and columns by $X^{t-1}$ and entries
\[
  M(f)_{x,y}=T(f,\eps_{x_1},\dots,\eps_{x_r},\eps_{y_1},\dots,\eps_{y_{t-1}}).
\]
If $S\subseteq[d]$ and both $S$ and its complement have at most $t$ elements,
then for functions $g$ of the coordinates in $S$ and $g'$ of the others
\begin{equation}\label{eq:flat}
  |\E_pgg'|\le(\E_p|g|^2)^{1/2}(\E_p|g'|^2)^{1/2}\le K\norm g\,\norm{g'} .
\end{equation}
So the corresponding flattening of $T$ has norm at most $K$. For a vector $\xi$,
\[
  \xi^*\Big(\sum_xM(\eps_x)M(\eps_x)^*\Big)\xi=\sum_x\norm{M(\eps_x)^*\xi}^2
\]
is the squared norm of the contraction of $\ov\xi$ with the flattening of $T$ in
which the parts have sizes $r$ and $1+(t-1)=t$. Similarly the other sum in \eqref{eq:cuts}
corresponds to the sizes $t-1$ and $1+r$. Since $r+1\le t$, \eqref{eq:cuts} holds.
\Cref{eq:slot} holds because $f_2\otimes\cdots\otimes f_{r+1}$ and
$f_{r+2}\otimes\cdots\otimes f_d$ are vectors of norms
$\prod_{i=2}^{r+1}\norm{f_i}$ and $\prod_{i=r+2}^d\norm{f_i}$. Finally
$\Delta=n^r+n^{t-1}\le n^d$.

If $r\ge2$ one cannot isolate a single coordinate against all the others. For
$p_0$ the squared Hilbert--Schmidt norm of $T$ is at least
$n^d\sum_{x\in I}p_0(x)^2\ge cn^{r}$, as $p_0$ gives mass about $n^{-t}$ to about
$n^t$ tuples. A flattening with $n$ rows has rank at most $n$, so its norm is at least
$cn^{(r-1)/2}$.

\section{Near-maximizers and stationary directions}\label{sec:directions}

In this section constants depend only on $d,t,K$. We do not use (P5).
Recall that $F(f)=\E_p\prod_if(x_i)$, and let $F_0$ be the same form for $p_0$.

\begin{lemma}\label[lemma]{lem:cond}
For $f_1,\dots,f_d\in L^2(X)$ we have
$|T(f_1,\dots,f_d)|\le K\prod_i\norm{f_i}$, and for every $x\in X$
\begin{equation}\label{eq:cond}
   \Big|\E_p\Big[\prod_{i=2}^df_i(x_i)\,\Big|\,x_1=x\Big]\Big|
      \le K\prod_{i=2}^d\norm{f_i}.
\end{equation}
For $p_0$ both bounds hold with $K$ replaced by $1$.
\end{lemma}
\begin{proof}
The first bound is \eqref{eq:flat}. For the second divide the $d-1$
coordinates into groups of $r$ and $t-1$. Both sizes are at most $t-1$, so
given $x_1=x$ each group has density at most $K$ with respect to the uniform
product law. Apply Cauchy--Schwarz. For $p_0$ the densities equal one.
\end{proof}

\subsection{Stability}
\begin{lemma}\label[lemma]{lem:stable}
For $\delta$ small we have $|F(f)|\le1$ whenever $\norm f=1$.
Moreover there is $\eps_1>0$ with the following property. Suppose $\norm f=1$ and
$F(f)=1-\tau$ is real with $0\le\tau\le\eps_1$. Put $a=|f|$ and write
$f=a\phi$ with $|\phi|=1$, where $\phi=1$ at the zeros of $f$. Then
\begin{equation}\label{eq:stable}
  \norm{a-1}^2\le\tau,\qquad
  \E_p\Big|\prod_{i=1}^d\phi(x_i)-1\Big|^2\le C\tau .
\end{equation}
\end{lemma}
\begin{proof}
Let $\norm f=1$ and $R\ge1$. Replacing $f$ by
$f\ind_{\{|f|\le R\}}$ in one place after another changes $F(f)$ by
at most $dK\E|f|\ind_{\{|f|>R\}}\le dK/R$, using \eqref{eq:cond} with
$x_1$ in the place under consideration. The same holds for $F_0$. Applying (P4) to the truncated function
divided by $R$, and then \eqref{eq:cond} for $p_0$, we get
\[
  |F(f)|\le|F_0(f)|+\frac{2dK}R+R^d\delta
         \le\E|f|+\frac{2dK}R+R^d\delta .
\]
Suppose $|F(f)|\ge1-\eps_1$ and put $a=|f|$, $b=a-1$. Then
\[
  \norm b^2=2-2\E a\le2\Big(\eps_1+\frac{2dK}R+R^d\delta\Big).
\]
Choosing first $R$ large, then $\eps_1$ and $\delta$ small, we can make
$\norm b$ as small as we like. Since $\norm a=1$ we have $\E b=-\frac12\norm b^2$.
Expand $F(a)$ in $a=1+b$. Each of the $\binom d2$ terms with two factors $b$ differs
from $(\E b)^2$ by at most $\delta\norm b^2$ by (P3), and a term with $j\ge3$ factors is
at most $K\norm b^j$. Therefore
\[
  |F(f)|\le F(a)\le1-\frac d2\norm b^2
     +\binom d2\Big(\frac{\norm b^4}4+\delta\norm b^2\Big)+2^dK\norm b^3
     \le1-\norm b^2,
\]
because $d/2\ge2$ and $\norm b,\delta$ are small. This shows $|F(f)|\le1$ in all
cases, and $\norm b^2\le\tau$ if $F(f)=1-\tau$.

In that case
\[
  \E_p\prod_ia(x_i)\Big(1-\Re\prod_i\phi(x_i)\Big)=F(a)-\Re F(f)\le\tau .
\]
We have $1-\Re\zeta=\frac12|\zeta-1|^2$ for $|\zeta|=1$. On the tuples with all
$a(x_i)\ge\frac12$ the product of the $a(x_i)$ is at least $2^{-d}$, so these tuples contribute
at most $2^{d+1}\tau$ to the second quantity in \eqref{eq:stable}. The other
tuples have probability at most $d\,U_1(a<\frac12)\le4d\norm b^2\le4d\tau$ by (P1), and
contribute at most $16d\tau$.
\end{proof}

Under the assumptions of the second part of \cref{lem:stable}, for all $g,g'\in L^2(X)$
\begin{align}
 |T(g,f,\dots,f)-\E g\ov\phi|&\le C\sqrt\tau\,\norm g,      \label{eq:one}\\
 |T(g,g',f,\dots,f)-\E g\ov\phi\;\E g'\ov\phi|
       &\le C(\sqrt\tau+\delta)\norm g\,\norm{g'}.           \label{eq:two}
\end{align}
Indeed, by multilinearity and $\norm{f-\phi}=\norm{a-1}\le\sqrt\tau$ we may
replace $f$ by $\phi$ at a cost $C\sqrt\tau$ times the norms. Write
$\prod_{i\ge2}\phi(x_i)=\ov\phi(x_1)(1+\zeta)$ with
$\zeta=\prod_{i\ge1}\phi(x_i)-1$. By Cauchy--Schwarz, (P1) and
\eqref{eq:stable}, the term with $\zeta$ costs at most $C\sqrt\tau\norm g$. This proves
\eqref{eq:one}. For \eqref{eq:two} write
$\prod_{i\ge3}\phi(x_i)=\ov\phi(x_1)\ov\phi(x_2)(1+\zeta)$ and use
$\E_p|g(x_1)g'(x_2)|^2\le(1+\delta)\norm g^2\norm{g'}^2$ for the term with $\zeta$,
and (P3) for the other one.

\subsection{Stationary directions}
\begin{definition}
A \emph{direction} is a function $u$ with $\norm u=1$, $\lambda=F(u)>0$ and
\begin{equation}\label{eq:stationary}
  T(g,u,\dots,u)=\lambda\ip ug\quad(g\in L^2(X)),
\end{equation}
or equivalently $\E_p[\prod_{i\ge2}u(x_i)\,|\,x_1=x]=\lambda\ov u(x)$ for all $x$.
Its \emph{value} is $\lambda$, and we write $\tau=1-\lambda$, $a=|u|$ and $u=a\phi$, with
$\phi=1$ where $u=0$.
\end{definition}

The constant function $1$ is a direction of value one, by (P1). If $u$ and
$\omega u$ are both directions with $|\omega|=1$, then $\omega^d=1$. We identify proportional
directions, and choose one in each class.

\begin{lemma}\label[lemma]{lem:stationary}
There are $\eps_2\in(0,1)$ with $\eps_2\le\eps_1$ and $\kappa\in(0,1)$ such that for $\delta$ small the following holds.
\begin{enumerate}
\item[(a)] If $\norm f=1$ and $|F(f)|\ge1-\tau$ with $0\le\tau\le\eps_2$, there is a
direction $u$ of value at least $1-\tau$ with
$1-|\ip uf|^2\le C\tau$.
\item[(b)] If $u,u'$ are non-proportional directions of value at least $1-\eps_2$,
then $|\ip u{u'}|^2\le1-\kappa^2$.
\item[(c)] A direction of value $1-\tau\ge1-\eps_2$ satisfies
\begin{equation}\label{eq:amplitude}
   a\le 2K,\qquad \E|a^2-1|\le C\tau .
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
(a) We may suppose that $F(f)=1-\tau$, decreasing $\tau$ and rotating $f$ if
necessary. Up to a factor of modulus one, every unit vector $g$ equals
$\sqrt{1-v^2}f+vf'$ with $f'\perp f$, $\norm{f'}=1$ and
$v^2=1-|\ip fg|^2$. Here $|\ip\phi{f'}|=|\ip{\phi-f}{f'}|\le\sqrt\tau$. Expanding
$F(g)$ and using \eqref{eq:one}, \eqref{eq:two} and
\cref{lem:cond} for the terms with at least three factors $f'$, we obtain
\begin{align*}
 |F(g)|&\le(1-v^2)^{d/2}(1-\tau)+C\sqrt\tau v+C(\sqrt\tau+\delta)v^2+Cv^3\\
  &\le1-\tau-\tfrac14v^2+C\sqrt\tau v\qquad(0\le v\le v_0),
\end{align*}
where $v_0>0$ is a small constant and $\tau,\delta$ are small. So if $v\le v_0$ and
$|F(g)|\ge1-\tau$, then $v\le4C\sqrt\tau$, which is less than
$v_0$ for $\eps_2$ small. The maximum of $|F|$ over the compact
set of unit vectors with $v\le v_0$ is at least $|F(f)|=1-\tau$. So it is attained at some $u$ with
$v\le4C\sqrt\tau<v_0$, in the relative interior. Rotate $u$ so that $F(u)>0$. For each $g$ the real function
$s\mapsto\Re F((u+sg)/\norm{u+sg})$ has a local maximum at $s=0$. Its
derivative is $d\,\Re\big(T(g,u,\dots,u)-F(u)\ip ug\big)$. Replacing
$g$ by $\ii g$ treats the imaginary part, and \eqref{eq:stationary} follows.

(b) Multiplying $u'$ by a number of modulus one, write
$u'=\sqrt{1-v^2}u+vf'$ with $f'\perp u$, $\norm{f'}=1$, $v>0$. This changes
\eqref{eq:stationary} for $u'$ only by replacing $\lambda'$ by a number of modulus $\lambda'$.
Take $g=f'$ there. The right side has modulus $\lambda'v$. Expanding the left side, the
term with no $f'$ among the last $d-1$ arguments vanishes by \eqref{eq:stationary} for
$u$. By \eqref{eq:two} and $|\ip\phi{f'}|\le\sqrt{\eps_2}$ the terms with one
$f'$ are at most $C(\sqrt{\eps_2}+\delta)v$. The others are at most $Cv^2$. Thus
$(1-\eps_2)v\le C(\sqrt{\eps_2}+\delta)v+Cv^2$, and $v\ge\kappa$ when
$\eps_2,\delta$ are small.

(c) By \eqref{eq:stationary} and \eqref{eq:cond}, $\lambda a\le K$, so
$a\le2K$. Let $b=a-1$ and expand
\[
  \lambda a(x)\le\E_p\Big[\prod_{i=2}^d(1+b(x_i))\,\Big|\,x_1=x\Big].
\]
By (P3) each term with one factor $b$ is at most
$\E b+\delta\E|b|\le\delta\E|b|$, since $\E b\le0$. In a term with at least two factors keep two of
them and bound the others by $2K$. Two coordinates, given $x_1=x$,
have density at most $K$, because $t\ge3$. So these terms are at most
$C(\E|b|)^2\le C\norm b^2\le C\tau$. Since $1/\lambda\le1+2\tau$, we get
$b(x)\le C\delta\E|b|+C\tau$ for every $x$. Hence
\[
   \E|b|=2\E b_+-\E b\le2C\delta\E|b|+2C\tau+\tfrac12\tau ,
\]
and $\E|b|\le C\tau$ for $\delta$ small. Finally $|a^2-1|\le(2K+1)|b|$.
\end{proof}

\section{The number of directions}\label{sec:number}

\subsection{Contracting tensor powers}
The following lemma bounds the number of near-maximizers of $F_0$ with small inner products. It does not use that they are
stationary.

\begin{lemma}\label[lemma]{lem:few}
Let $0<\lambda\le1$, $0\le b\le1$ and $m\ge0$. Let $u_1,\dots,u_J$ be unit vectors of $L^2(X)$ with
$|F_0(u_i)|\ge\lambda$ for all $i$ and $|\ip{u_i}{u_j}|\le b$ for $i\ne j$. Then
\[
   J\lambda^{2m}\le n^r\,(1+Jb^m).
\]
\end{lemma}
\begin{proof}
Note that $d-2r=t-r\ge1$. For $g\in L^2(X^t)$ define a function on $X^r$ by
\[
  (\cT g)(y)=\E_{p_0}\big[g(x_1,\dots,x_r,x_{2r+1},\dots,x_d)\,\big|\,(x_{r+1},\dots,x_{2r})=y\big].
\]
By \cref{lem:marginals} the $t$ arguments of $g$ are uniformly distributed under $p_0$, and so are the other $r$
coordinates. So $\cT\colon L^2(X^t)\to L^2(X^r)$ is a contraction, by Jensen's inequality.

Let $u$ be a unit vector and $\mathsf B_ug=\cT(g\otimes u^{\otimes(t-r)})$ for $g\in L^2(X^r)$. Since $p_0$ is symmetric,
$\mathsf B_u^*=\mathsf B_{\ov u}$. Put $s_0=u^{\otimes r}$, and let $s_{i+1}$ be $\mathsf B_us_i$ for even $i$ and
$\mathsf B_{\ov u}s_i$ for odd $i$. For $i\ge1$ the operators that lead from $s_{i-1}$ to $s_i$ and from $s_i$ to $s_{i+1}$ are
adjoint to each other, so that
\[
  \norm{s_i}^2=\ip{s_{i-1}}{s_{i+1}}\le\norm{s_{i-1}}\,\norm{s_{i+1}} .
\]
Moreover $\norm{s_0}=1$ and $\norm{s_1}\ge|\ip{\ov u^{\otimes r}}{s_1}|=|F_0(u)|$. If $F_0(u)\ne0$, it follows by induction that
$\norm{s_i}>0$ and $\norm{s_{i+1}}\ge|F_0(u)|\,\norm{s_i}$ for all $i\ge0$. Hence $\norm{s_m}\ge|F_0(u)|^m$.

On the other hand, by the definition of the $s_i$ we have $s_m=\cT_m\Phi_m(u)$. Here $\cT_m$ is a composition of $m$
operators of the form $\cT\otimes I$, hence a contraction into $L^2(X^r)$ which does not depend on $u$, and $\Phi_m(u)$ is a tensor product
of $r+m(t-r)$ functions, each equal to $u$ or $\ov u$, the choice depending only on the position. Thus
$\norm{\Phi_m(u_i)}=1$, and for $i\ne j$
\[
   |\ip{\Phi_m(u_i)}{\Phi_m(u_j)}|=|\ip{u_i}{u_j}|^{r+m(t-r)}\le b^m .
\]
So the Gram matrix of $\Phi_m(u_1),\dots,\Phi_m(u_J)$ has norm at most $1+Jb^m$, and
$\sum_i|\ip\psi{\Phi_m(u_i)}|^2\le(1+Jb^m)\norm\psi^2$ for every $\psi$. Apply this to $\psi=\cT_m^*e$, where $e$ runs through an
orthonormal basis of $L^2(X^r)$, which has $n^r$ elements. Summing over $e$ we get
\[
  J\lambda^{2m}\le\sum_i\norm{\cT_m\Phi_m(u_i)}^2\le n^r(1+Jb^m). \qedhere
\]
\end{proof}

\subsection{Correlations}
\begin{lemma}\label[lemma]{lem:corr}
There is $\eps_3\in(0,\eps_2]$, depending on the data, such that for $\delta$ small, $0<\eps\le\eps_3$ and $n$
large, any two non-proportional directions $u=a\phi$, $u'=a'\phi'$ of value at least $1-\eps$ satisfy
\[
   |\E\phi\ov{\phi'}|,\ |\ip u{u'}|\le C(\eps+\rho_n)^{1/(2r)} .
\]
In particular $|\E u|\le C(\eps+\rho_n)^{1/(2r)}$ if $u$ is not proportional to $1$.
\end{lemma}
\begin{proof}
Put $z=\phi\ov{\phi'}$. For numbers $\zeta,\zeta'$ of modulus one
$|\zeta\ov{\zeta'}-1|\le|\zeta-1|+|\zeta'-1|$. So \eqref{eq:stable} gives
$\E_p|\prod_iz(x_i)-1|^2\le C\eps$, and by (P5)
\[
   \E_{p_0}\Big|\prod_{i=1}^dz(x_i)-1\Big|^2\le C(\eps+\rho_n).
\]
The modulus here equals
$\big|\prod_{i\le r}z(x_i)-\prod_{i>r}\ov z(x_i)\big|$. By \cref{lem:marginals} the
groups of $r$ and $t$ coordinates are both uniformly distributed under $p_0$, so the two
products have expectations $(\E z)^r$ and $(\ov{\E z})^t$. With $\theta=|\E z|$,
\[
   \theta^r\le\theta^t+C(\eps+\rho_n)^{1/2}.
\]
Further $|\E\ov u'u-\E z|\le\E|aa'-1|\le2\sqrt\eps$ by
$\norm{a-1},\norm{a'-1}\le\sqrt\eps$. By \cref{lem:stationary}(b) we have
$\theta\le\sqrt{1-\kappa^2}+2\sqrt\eps\le1-\kappa^2/4$ for $\eps_3$ small. As $t>r$ this gives
$\theta^r(1-\theta^{t-r})\ge\frac14\kappa^2\theta^r$, which yields the bound for $\theta$.
It implies the one for $\ip u{u'}$, since $r\ge1$. For the last assertion take $u'=1$.
\end{proof}

\subsection{The number of directions}
\begin{proposition}\label[proposition]{prop:number}
Let $\delta$ be small.
\begin{enumerate}
\item[(a)] There is $\eps_3'\in(0,\eps_3]$, depending on the data, such that for large $n$ there are at most $4n^{r+1}$ directions of
value at least $1-\eps_3'$.
\item[(b)] Let $L_0>0$. For $n\ge n_0(L_0)$ there are at most $2n^r$ directions of value at least $1-L_0(\log n)/n$.
\end{enumerate}
\end{proposition}
\begin{proof}
Let $0<\eps\le\eps_3$ and let $u_i=a_i\phi_i$, $1\le i\le J$, be non-proportional directions of value at least $1-\eps$. By
\eqref{eq:stable} and (P5),
\[
  2-2\Re F_0(\phi_i)=\E_{p_0}\Big|\prod_{l=1}^d\phi_i(x_l)-1\Big|^2\le C(\eps+\rho_n).
\]
With \cref{lem:corr}, the unit vectors $\phi_i$ satisfy
\begin{equation}\label{eq:phasevalue}
  |F_0(\phi_i)|\ge1-C(\eps+\rho_n),\qquad |\ip{\phi_i}{\phi_j}|\le C(\eps+\rho_n)^{1/(2r)}\quad(i\ne j).
\end{equation}

(a) If $\eps=\eps_3'$ is small and $n$ is large, \cref{lem:few} applies to the $\phi_i$ with $\lambda=2^{-1/2}$ and $b=2^{-r-2}$. Take
$m=\lfloor\log_2n\rfloor+1$, so that $n<2^m\le2n$. Then $n^rb^m\le2^{rm-(r+2)m}=2^{-2m}\le\frac12\,2^{-m}$, and the lemma gives
$J2^{-m}\le n^r+\frac12J2^{-m}$. Hence $J\le2^{m+1}n^r\le4n^{r+1}$.

(b) For large $n$ we have $\eps:=L_0(\log n)/n\le\min(\rho_n,\eps_3)$, and \eqref{eq:phasevalue} allows $\lambda=1-C\rho_n$ and
$b=C\rho_n^{1/(2r)}$. Take $m=2r^2+1$. Then
\[
   n^rb^m\le Cn^r\rho_n^{r+1/(2r)}=C(\log n)^{2r}\rho_n^{1/(2r)}\to0,
\]
while $\lambda^{2m}\to1$. The lemma gives $J(1-o(1))\le n^r$.
\end{proof}

\subsection{Reduction to sectors}
Let $u$ be a direction. Write $f=Au+f^\perp$ with $A=\ip uf$ and
$f^\perp\perp u$. For a polynomial $P$ of degree $s$ and $0<\alpha<1$ let
$\Pi_uP$ be the sum of the terms of degree at most $\alpha s$ in $\xi$ of
$P(Au+\xi f^\perp)$, evaluated at $\xi=1$. Monomials in an orthonormal basis containing
$u$ are orthogonal for the pairing \eqref{eq:pairing}, so
$\pair{\Pi_uP}Q=\pair P{\Pi_uQ}$.

\begin{lemma}\label[lemma]{lem:sectors}
Let $0<\alpha\le1/10$. There is $\eps_4=\eps_4(\alpha)\in(0,\eps_3']$, depending also on the data, such
that for $0<\eps\le\eps_4$ and $\delta$ small the following holds. Let $\cU$ be the set of
directions of value at least $1-\eps$. If $s=n-|Y|=dk+h$, $|Y|\le y_0$, $0\le h\le h_0$ and $n$ is large,
then
\[
  \Big|\pair{F^kL^h}{Q_Y}-\sum_{u\in\cU}\pair{\Pi_u(F^kL^h)}{Q_Y}\Big|\le e^{-c_\eps n}
  \qquad\text{for some }c_\eps=c_\eps(\alpha,\eps)>0 .
\]
\end{lemma}
\begin{proof}
On the unit sphere the inequality between arithmetic and geometric means gives
$|Q_Y|\le(n/s)^{s/2}\le e^{y_0/2}$. The term of degree $j$ in $\xi$ of a polynomial is
obtained by averaging over the rotations $f\mapsto Au+e^{\ii\theta}f^\perp$,
so $|\Pi_uQ_Y|\le(s+1)e^{y_0/2}$ there. Put
$P=Q_Y-\sum_{u\in\cU}\Pi_uQ_Y$. By \cref{prop:number}(a), $|P|\le\Pi$ on the sphere,
where $\Pi=(1+4(s+1)n^{r+1})e^{y_0/2}$.

Let $0<\delta'\le\eps$ and let $\norm f=1$ with $|F(f)|\ge1-\delta'$. By
\cref{lem:stationary}(a) there is $u\in\cU$ with
$v^2:=1-|\ip uf|^2\le C\delta'$. The polynomial $Q_Y-\Pi_uQ_Y$ has only terms of
degree $j>\alpha s$ in $f^\perp$. Replacing $f^\perp$ by $2f^\perp$ multiplies such a term
by $2^j$ and $\norm f^2$ by $1+3v^2$. Hence
\[
   |(Q_Y-\Pi_uQ_Y)(f)|\le(s+1)e^{y_0/2}\,2^{-\alpha s}(1+3v^2)^{s/2}.
\]
If $u'\in\cU$ is another direction, then $\Pi_{u'}Q_Y$ has degree at least
$(1-\alpha)s$ in the component along $u'$. Replacing this component, whose
norm is $v'=|\ip{u'}f|$, by its double gives
\[
   |\Pi_{u'}Q_Y(f)|\le(s+1)e^{y_0/2}\,2^{-(1-\alpha)s}(1+3v'^2)^{s/2}.
\]
Here $v'\le|\ip{u'}u|+v\le C(\eps+\rho_n)^{1/(2r)}+C\sqrt{\delta'}$ by
\cref{lem:corr}. If $\eps$ is small then $v'\le1/10$. If also $\delta'$ is small
in terms of $\alpha$ and $\eps$, both bounds are exponentially small in $s$, and so is their sum
over the at most $4n^{r+1}$ directions. So \eqref{eq:testhyp} holds with a constant $\delta$
there that is positive and depends on $\alpha,\eps$ and the data. By \cref{lem:stable} $|F|\le1$ on the
sphere, and $|L|\le1$. \Cref{lem:contour} with $\Psi=L^h$, $a=h\le h_0$, gives
$|\pair{F^kL^h}P|\le\Pi e^{-ck}$. Since
$\pair{F^kL^h}{\Pi_uQ_Y}=\pair{\Pi_u(F^kL^h)}{Q_Y}$, this is the assertion.
\end{proof}

\section{Expansion at one direction}\label{sec:words}

Fix a direction $u=a\phi$ of value $\lambda=1-\tau$ with $\tau\le\eps_2$, and
$0<\alpha\le\alpha_0$, where $\alpha_0\le1/(16d^4)$ depends only on the data.
In this section and the next two the constants $c,C$ do not depend on $\alpha$, $u$ or $\delta$,
and $n$ is large in terms of $\alpha$ and the data. We suppose $|Y|\le y_0$, $0\le h\le h_0$ and $s=n-|Y|=dk+h$.

\subsection{Rows and words}
With $A=\ip uf$ put $W_x=f(x)-u(x)A$, the value of $f^\perp$ at $x$. Then
\begin{equation}\label{eq:centred}
  \E_x\ov u(x)W_x=0 .
\end{equation}
Expanding $F(Au+f^\perp)$ gives one term for each set $S\subseteq[d]$ of
places where $f^\perp$ is taken. We call them the active places. The term
$S=\varnothing$ is $\lambda A^d$. The terms with $|S|=1$ are
$A^{d-1}T(f^\perp,u,\dots,u)=0$ by \eqref{eq:stationary}. So
\begin{equation}\label{eq:expandF}
  F(f)=\lambda A^d+\sum_{|S|\ge2}A^{d-|S|}F_S,\qquad
  F_S=\E_p\prod_{i\notin S}u(x_i)\prod_{i\in S}W_{x_i},
\end{equation}
while $L(f)=(\E u)A+\E_xW_x$. This is where the uncovered points enter. Each of the $h$ factors $L$
is small away from the constant direction, because $|\E u|$ is small and because, as we shall see, a single active letter costs about
$n^{-1/2}$.

Let $|S|=l$. We write $F_S=\int\prod_{i=1}^lW_{x_i}\,d\nu_S(x)$ for a complex measure
$\nu_S$ on $X^l$, as follows. If $l\ge3$, take the measure given by
\eqref{eq:expandF}, so that by \eqref{eq:amplitude}
\begin{equation}\label{eq:longrow}
   |\nu_S|\le(2K)^dp_l,\qquad p_l:=\text{law of }l\text{ coordinates of }p .
\end{equation}
If $l=2$, the density of this measure with respect to $U_2$ is
$g(x,x')\,\E_p[\prod_{i\ge3}u(x_i)\,|\,x_1=x,x_2=x']$, where $g$ is the density in
(P3). By \eqref{eq:centred} we may subtract $\lambda\ov u(x)\ov u(x')$, and take the density
\begin{equation}\label{eq:pairrow}
  \Gamma(x,x')=g(x,x')\,\E_p\Big[\prod_{i=3}^du(x_i)\,\Big|\,x_1=x,x_2=x'\Big]
         -\lambda\ov u(x)\ov u(x').
\end{equation}

\begin{lemma}\label[lemma]{lem:pairnorm}
We have $|\Gamma|\le C$ and $\norm\Gamma_{L^1(X^2)}\le\norm\Gamma_{L^2(X^2)}\le C(\tau+\delta)^{1/2}$. If
$u=1$ then $\Gamma=g-1$, so that $|\Gamma|\le\delta$ and $\Gamma(x,x)=0$.
\end{lemma}
\begin{proof}
The first bound follows from $a\le2K$ and $g\le2$. Let $\Gamma_0$ be the first term on the right of \eqref{eq:pairrow}. By Jensen's
inequality and $g\le1+\delta$,
\[
  \norm{\Gamma_0}^2\le(1+\delta)\,\E_p\prod_{i=3}^da(x_i)^2\le1+C(\tau+\delta).
\]
The last step uses $\big|\prod_{i\ge3}a(x_i)^2-1\big|\le C\sum_{i\ge3}|a(x_i)^2-1|$, which holds since $a\le2K$, together with (P1) and
\eqref{eq:amplitude}. The function $\ov u\otimes\ov u$ has norm one, and
$\ip{\ov u\otimes\ov u}{\Gamma_0}=\E_p\prod_iu(x_i)=\lambda$. Therefore
\[
  \norm\Gamma^2=\norm{\Gamma_0-\lambda\,\ov u\otimes\ov u}^2=\norm{\Gamma_0}^2-\lambda^2\le1-\lambda^2+C(\tau+\delta)\le C(\tau+\delta).
\]
The case $u=1$ is clear, since $g(x,x)=1$ as noted in \cref{sec:laws}.
\end{proof}

A \emph{list} consists of an integer $0\le j\le k$, a sequence $S_1,\dots,S_j$ of subsets
of $[d]$ with at least two elements, and a set of $h'\le h$ of the $h$ factors $L$.
It describes the terms of $F^kL^h$ in which $j$ factors $F$ contribute $F_{S_i}$, the
other $k-j$ contribute $\lambda A^d$, the chosen $h'$ factors $L$ contribute $\E_xW_x$, and
the other ones $(\E u)A$. Here $\binom kj$ choices of the $j$ factors give the same result.
Let $N=j+h'$ and $q=\sum_i|S_i|+h'$, so that $N\le q\le dN$.
The projection $\Pi_u(F^kL^h)$ consists of the lists with $q\le\alpha s$. The contribution of a
list to $\pair{\Pi_u(F^kL^h)}{Q_Y}$ is
\begin{equation}\label{eq:list}
 \cL=\binom kj\lambda^{k-j}(\E u)^{h-h'}
   \int\pair{A^{s-q}\,W_{x_1}\cdots W_{x_q}}{Q_Y}\,d\nu_1\cdots d\nu_N .
\end{equation}
Here each of the $N$ \emph{rows} is a tuple of letters with the measure $\nu_{S_i}$, or a single
uniform letter for each of the $h'$ chosen factors $L$, and $(x_1,\dots,x_q)$ is the \emph{word} formed by the letters of all rows.

\subsection{The test on a word}
\begin{lemma}\label[lemma]{lem:word}
Let $q\le\alpha s$ and let $m_x$ be the number of occurrences of $x$ in the word
$(x_1,\dots,x_q)$. Let $\mathsf Y$ have density $v^se^{-v}/s!$ on $v>0$, and $\mathsf V=n/\mathsf Y$. Then
\begin{multline}\label{eq:word}
 \big|\pair{A^{s-q}W_{x_1}\cdots W_{x_q}}{Q_Y}\big|\\
  =\bigg|\E\prod_{x\notin Y,\,m_x=0}a(x)\prod_{x\notin Y,\,m_x>0}a(x)^{m_x-1}\big(a(x)^2-m_x\mathsf V\big)
   \prod_{x\in Y}a(x)^{m_x}\bigg| .
\end{multline}
\end{lemma}
\begin{proof}
Expand each $W_{x_i}=f(x_i)-u(x_i)A$. Suppose that $f(x_i)$ is kept for the indices $i$ in a
set $E$. The result is zero unless the letters $x_i$, $i\in E$, are distinct and not in $Y$. In
that case, since $A=n^{-1/2}\sum_x\ov u(x)z_x$ and $f(x)=\sqrt n\,z_x$, the coefficient of
$\prod_{x\notin Y}z_x$ in $A^{s-|E|}\prod_{i\in E}f(x_i)$ is
$(s-|E|)!\,n^{|E|-s/2}\prod\ov u(x)$, over the letters $x\notin Y$
different from all $x_i$, $i\in E$. As $Q_Y=n^{s/2}\prod_{x\notin Y}z_x$,
\[
 \pair{A^{s-|E|}\prod_{i\in E}f(x_i)}{Q_Y}=\frac{n^{|E|}}{(s)_{|E|}}\prod_{x\notin Y,\,x\notin\{x_i:i\in E\}}\ov u(x),
\]
and $n^i/(s)_i=\E\mathsf V^i$ for $0\le i\le s$. Sum over $E$. A letter $x\notin Y$ with $m_x>0$ is
kept either not at all or in exactly one of its $m_x$ occurrences. It contributes
\[
  (-u)^{m_x}\ov u+m_x(-u)^{m_x-1}\mathsf V=(-1)^{m_x}u^{m_x-1}(|u|^2-m_x\mathsf V)
\]
at $x$. A letter of $Y$ contributes $(-u)^{m_x}$ and a letter outside $Y$ that
does not occur gives $\ov u$. The phases are constant.
\end{proof}

A letter is \emph{single} if $m_x=1$. Put, for a list with $N\ge1$,
\[
  \beta=\sqrt{N/n},\qquad D_x=|a(x)^2-1|+\ind_{\{x\in Y\}},\qquad
  \vartheta=\tau+|Y|/n,\qquad \xi=\min(1,\vartheta/\beta).
\]
Since $N\le q\le\alpha n$ we have $\beta\le\sqrt\alpha$.

\begin{lemma}\label[lemma]{lem:single}
If $N\ge1$ and $q\le\alpha s$, the quantity \eqref{eq:word} is at most
$C^N\prod_{x\text{ single}}(\beta+D_x)$.
\end{lemma}
\begin{proof}
By $a\le e^{(a^2-1)/2}$ and $\E a^2=1$, the letters that do not occur and are not in $Y$
contribute at most $\exp(\frac12(n-(n-|Y|-q)))=e^{(|Y|+q)/2}\le C^N$. A letter with $m_x\ge2$ contributes at most
$C^{m_x}(1+\mathsf V)$, as $a\le2K$. A single letter in $Y$ contributes $a(x)\le CD_x$, and a single letter outside $Y$ at most
$|a(x)^2-1|+|\mathsf V-1|$. Expand the product of the latter bounds over the single letters. In each term there are $i$ factors
$|\mathsf V-1|$ and $i'$ factors $1+\mathsf V$ with $i+i'\le q$, and H\"older's inequality gives
\[
  \E|\mathsf V-1|^i(1+\mathsf V)^{i'}\le\norm{\mathsf V-1}_{2q}^i\,\norm{1+\mathsf V}_{2q}^{i'} ,
\]
where the subscript denotes the norm in $L^{2q}$ of the probability space. Summing the terms again, we see that it is
enough to show that
\begin{equation}\label{eq:gammamoments}
   \norm{1+\mathsf V}_{2q}\le C,\qquad \norm{\mathsf V-1}_{2q}\le C\sqrt{q/n}\le C\beta .
\end{equation}

We have $4q\le s/2$ and $\E\mathsf Y^{-4q}=1/(s)_{4q}$, so $\norm{1/\mathsf Y}_{4q}\le(s-4q)^{-1}\le C/n$. For
$|\theta|\le\frac12$,
\[
  \E e^{\theta(\mathsf Y-s-1)}=e^{-\theta(s+1)}(1-\theta)^{-(s+1)}\le e^{(s+1)\theta^2}.
\]
By $v^{4q}\le(4q/(e\theta))^{4q}e^{\theta v}$ for $v\ge0$, applied with
$\theta=\frac12\sqrt{q/s}$ to both signs, $\norm{\mathsf Y-s-1}_{4q}\le C\sqrt{qs}$. Since
$|n-s-1|\le y_0+1$, also $\norm{n-\mathsf Y}_{4q}\le C\sqrt{qn}$. Now
$\mathsf V-1=(n-\mathsf Y)/\mathsf Y$ and the Cauchy--Schwarz inequality give the second
bound in \eqref{eq:gammamoments}, and the first one follows.
\end{proof}

We next replace $D_x$ by a smaller function. Put $U_x=D_x/(1+\vartheta/\beta)$. By
\eqref{eq:amplitude}, $\E D_x\le C\vartheta$, hence
\begin{equation}\label{eq:U}
  0\le U_x\le C,\qquad \E U_x\le C\beta\xi .
\end{equation}

\begin{proposition}\label[proposition]{prop:list}
For every list with $N\ge1$ and $q\le\alpha s$, and $\alpha_0$ small enough,
\begin{equation}\label{eq:listbound}
 |\cL|\le C^N\beta^{-2j}e^{-n\tau/(4d)}|\E u|^{h-h'}
     \int\prod_{x\text{ single}}(\beta+U_x)\,d|\nu_1|\cdots d|\nu_N| .
\end{equation}
\end{proposition}
\begin{proof}
We have $\beta+D_x\le(1+\vartheta/\beta)(\beta+U_x)$. There are at most $q\le dN$ single
letters, and $N/\beta=\beta n$, so this replacement costs at most
\[
  (1+\vartheta/\beta)^{dN}\le e^{d\beta n\vartheta}\le e^{d\sqrt\alpha(n\tau+y_0)}\le Ce^{n\tau/(4d)},
\]
since $d\sqrt\alpha\le1/(4d)$. As $2j\le q\le\alpha n$, we have $k-j\ge n/(2d)$ for
$n$ large and $\lambda^{k-j}\le e^{-n\tau/(2d)}$. Finally
$\binom kj\le(n/N)^jN^j/j!\le\beta^{-2j}e^N$. Insert these bounds and \cref{lem:single} in \eqref{eq:list}.
\end{proof}

\section{Summing over the letters}\label{sec:exposure}

We now bound the integral in \eqref{eq:listbound}. Each factor $F$ that
contributes a row costs $\beta^{-2}$ in \eqref{eq:listbound}, and the
integral must pay for it. A single letter brings a factor of about
$\beta$. A letter that occurs in several rows brings none, but it has
to coincide with a previous letter, which has probability about $N/n=\beta^2$.
So on average every letter is worth one factor $\beta$. The difficulty
is that in a row with more than $t$ letters only $t$ of them can be treated as
independent. We use three of them. After averaging over the order
of the rows they bring three factors $\beta$ for a long row. Rows with two letters
bring exactly the two factors needed, and there we use in addition the small norm of $\Gamma$.

\begin{lemma}\label[lemma]{lem:exposure}
Let $p$ be an admissible law with marginals $p_l$, and $C_1\ge1$. Consider $N\ge1$ rows. The $i$th row is a tuple in $X^{l_i}$, $1\le l_i\le d$, with
a positive measure $\mu_i$ on $X^{l_i}$ such that
\begin{itemize}
\item if $l_i=1$, then $\mu_i$ is uniform,
\item if $l_i=2$, then $\mu_i$ has density at most $C_1$ with respect to $U_2$ and total mass at most $\kappa_2$,
\item if $l_i\ge3$, then $\mu_i\le C_1p_{l_i}$.
\end{itemize}
Let $\beta=\sqrt{N/n}\le1$, $0\le\xi\le1$ and $0\le U_x\le C_1$ with
$\E U_x\le C_1\beta\xi$. Let $G\ge1$ and suppose that either $G=1$ or
\begin{equation}\label{eq:gaincond}
   G^6\beta\le1,\qquad G^6\xi\le1,\qquad G^6\kappa_2\le1,\qquad G^2\le N .
\end{equation}
Let $n_1,n_2,n_3$ be the numbers of rows with one, two, and at least three places. Then
\begin{equation}\label{eq:exposure}
  \int\prod_{x\text{ single}}(\beta+U_x)\,d\mu_1\cdots d\mu_N
      \le C^N\beta^{n_1+2n_2+3n_3}G^{-2n_2},
\end{equation}
where $C$ depends only on $C_1,d,K$.
\end{lemma}

\begin{proof}
\emph{Prices.} We reveal the rows in some order. When row $i$ is
revealed, let $E_i$ be the set of letters of the rows before it, and define
\[
   \cP_x=1+G^6\beta^{-1}U_x+\beta^{-2}\ind_{\{x\in E_i\}} .
\]
Since $|E_i|\le dN=d\beta^2n$ and $G^6\xi\le1$ if $G>1$,
\begin{equation}\label{eq:price}
   \E_x\cP_x\le1+C_1G^6\xi+d\le C .
\end{equation}
Let $A_i$ be the set of letters of row $i$ and $q_i=l_i-|A_i|$ the number of
internal repetitions. Define $Q_i$ as follows.
\begin{itemize}
\item If $q_i\ge1$, then $Q_i=n^{q_i}\prod_{x\in A_i}\cP_x$.
\item If $q_i=0$ and $l_i=1$, then $Q_i=\cP_x$ for the letter $x$ of the row.
\item If $q_i=0$ and $l_i=2$, then $Q_i=\prod_{x\in A_i}\cP_x+G^6$.
\item If $q_i=0$ and $l_i\ge3$, then $Q_i=\prod_{x\in A_i'}\cP_x$, where $A_i'$ is the set of the letters in the first
  three places of the row.
\end{itemize}
We claim that for every set $E_i$ with at most $dN$ elements
\begin{equation}\label{eq:rowcost}
   \int Q_i\,d\mu_i\le C .
\end{equation}
If $q_i\ge1$, then $l_i\ge2$ and $\mu_i$ gives mass at most $C_1n^{-l_i}$ to each tuple
with a repetition, by \cref{lem:marginals} when $l_i\ge3$. There are boundedly many
patterns of repetition. For each of them the sum of $Q_i\mu_i$ is at most
$C_1n^{q_i-l_i}(\sum_x\cP_x)^{|A_i|}=C_1(\E_x\cP_x)^{|A_i|}$. If $q_i=0$ and $l_i\le2$
the claim follows from \eqref{eq:price}, and $G^6\kappa_2\le1$ or $G=1$. If $q_i=0$ and $l_i\ge3$, the
first three coordinates of $p_{l_i}$ have a law with density at most $K$ with respect to $U_3$, because $t\ge3$. So the
integral is at most $C_1K(\E_x\cP_x)^3$.

\emph{The pointwise inequality.}
Fix the rows, in the support of the measures, and choose a uniformly random order of them. Let
$B_i\subseteq A_i$ be the set of letters of row $i$ that are single in the
whole word. We claim that
\begin{equation}\label{eq:jensen}
  \E\log Q_i\ge\log\Big(c\,g_i\prod_{x\in B_i}(\beta+U_x)\Big),\qquad
  g_i=\begin{cases}\beta^{-1}&l_i=1,\\ \beta^{-2}G^2&l_i=2,\\ \beta^{-3}&l_i\ge3.\end{cases}
\end{equation}
The following facts are used. First, $\cP_x\ge1$ always. Secondly, if $x\in B_i$ then $\cP_x\ge\beta^{-1}(\beta+U_x)$.
Thirdly, if $x\in A_i$ also occurs in another row, then that row precedes row $i$ with probability
$\frac12$. So $x\in E_i$ with probability at least $\frac12$, and then $\cP_x\ge\beta^{-2}$. So in the last case $\E\log\cP_x\ge\log\beta^{-1}$.

\emph{Case $l_i=1$.} The letter is single or occurs in another row, and
\eqref{eq:jensen} follows.

\emph{Case $q_i\ge1$.} The letters of $A_i$ that occur in no other row and are not single
occur at least twice in row $i$. There are at most $\min(q_i,|A_i|)$ of them. All others contribute $\beta^{-1}$, up to
the factors $\beta+U_x$. Since $n^{q_i}=N^{q_i}\beta^{-2q_i}$,
\[
  \E\log Q_i\ge\log\Big(N^{q_i}\beta^{-e}\prod_{x\in B_i}(\beta+U_x)\Big),\qquad
  e=2q_i+|A_i|-\min(q_i,|A_i|) .
\]
If $l_i=2$ then $e=2$, and $N\ge G^2$. If $l_i\ge3$ then $e\ge3$. Indeed, this is clear for
$q_i\ge2$, and if $q_i=1$ then $e=2+|A_i|-1\ge3$.

\emph{Case $q_i=0$, $l_i\ge3$.} Each of the three letters of $A_i'$ is single or occurs in another row. Hence
\[
  \E\log Q_i\ge\log\Big(\beta^{-3}\prod_{x\in B_i\cap A_i'}(\beta+U_x)\Big).
\]
The product may be extended to all $x\in B_i$ at the cost of a constant factor, since $\beta+U_x\le1+C_1$.

\emph{Case $q_i=0$, $l_i=2$.} If $A_i\cap E_i=\varnothing$ then
\begin{equation}\label{eq:freepair}
   Q_i\ge G^6\prod_{x\in B_i}\Big(1+\frac{U_x}\beta\Big)=G^6\beta^{-|B_i|}\prod_{x\in B_i}(\beta+U_x).
\end{equation}
To see this, note that
$R\prod_x(1+y_x)\le R+\prod_x(1+Ry_x)$ for $R\ge1$ and at most two numbers $y_x\ge0$, and take $R=G^6$ and
$y_x=U_x/\beta$. In general
\[
    Q_i\ge\beta^{-2|A_i\cap E_i|-|B_i|}\prod_{x\in B_i}(\beta+U_x).
\]
So with $s_i=2|A_i\cap E_i|+|B_i|$ and $\chi_i=\ind_{\{A_i\cap E_i=\varnothing\}}$ we have
$Q_i\ge\beta^{-s_i}G^{6\chi_i}\prod_{x\in B_i}(\beta+U_x)$ in all cases, and $\E s_i\ge2$. If a letter of $A_i$ occurs in at least
three rows, including row $i$, it is in $E_i$ with probability at least $\frac23$. Then
$\E s_i\ge2+\frac13$, and $\beta^{-1/3}\ge G^2$ by \eqref{eq:gaincond}. Otherwise at most two
other rows contain a letter of $A_i$, so that $\E\chi_i\ge\frac13$ and $G^{6\E\chi_i}\ge G^2$. This
proves \eqref{eq:jensen} in the last case.

\emph{Conclusion.} Every single letter belongs to exactly one $B_i$. By \eqref{eq:jensen} and Jensen's inequality
for the exponential function,
\[
  \prod_{x\text{ single}}(\beta+U_x)
    \le C^N\prod_ig_i^{-1}\,\exp\Big(\E\sum_i\log Q_i\Big)
    \le C^N\prod_ig_i^{-1}\;\E\prod_iQ_i ,
\]
where the expectation is over the order. For each order integrate
over the rows, beginning with the last one in this order, and use \eqref{eq:rowcost}. The integral of
$\prod_iQ_i$ is at most $C^N$. Averaging over the orders proves \eqref{eq:exposure}.
\end{proof}

\begin{remark}
The average over the orders is necessary. Take $t=3$ and $d=5$ and the four rows
$\{1,2\},\{3,4\},\{5,6\},\{1,2,3,4,5\}$. If the row with five letters is revealed
last, only three of its five coincidences can be used, which is worth $\beta^6$. The letter $6$ gives one more factor, and the other
letters of the first three rows give nothing. In total we have $\beta^7$, while
the four rows cost $\beta^{-8}$.
\end{remark}

\section{Proof of the general theorem}\label{sec:summation}

We prove \cref{thm:robust}. Recall that $W(Y,h)=\pair{F^kL^h}{Q_Y}$ by \cref{lem:coefficient}.

\subsection{The order of the choices}\label{sec:choices}
All constants below depend on the data $t,d,K,B,h_0,y_0$. We choose them in the following order.
\begin{enumerate}
\item The constants $\eps_2,\kappa$ of \cref{lem:stationary} and $\alpha_0$ of
  \cref{sec:words}. They provide a constant $C_2\ge1$ such that for all
  directions with $\tau\le\eps_2$, all $\alpha\le\alpha_0$ and all lists with $N\ge1$ and $q\le\alpha s$,
  \begin{equation}\label{eq:C2}
    |\cL|\le C_2^N\beta^{h'+n_3}G^{-2n_2}\,e^{-n\tau/(4d)}|\E u|^{h-h'} .
  \end{equation}
  Here $n_2,n_3$ are the numbers of rows with two and with at least three places. We may take $G=1$, or any
  $G\ge1$ satisfying \eqref{eq:gaincond} with $\kappa_2=C_2(\tau+\delta)^{1/2}$.
\item A number $G_0\ge1$ with $G_0^2\ge2^{d+2}C_2$.
\item $\alpha\le\alpha_0$, $\alpha\le1/10$, with $G_0^6\sqrt\alpha\le1$ and
  $\exp\big(-(8d\,G_0^6\sqrt\alpha)^{-1}\big)\le(2^{d+2}C_2)^{-1}$.
\item $\eps\le\min(\eps_2,\eps_3,\eps_4(\alpha))$ and $\delta_0$ with $G_0^6C_2(\eps+\delta_0)^{1/2}\le1$. We also take
  $\delta_0$ so small that all statements above proved for $\delta$ small hold for $\delta\le\delta_0$.
\item $L_0=8d(r+2)$, and finally $n$ large.
\end{enumerate}
To obtain \eqref{eq:C2}, apply \cref{lem:exposure} to \eqref{eq:listbound}, with $\mu_i=|\nu_i|$. The hypotheses hold by
\eqref{eq:longrow}, \cref{lem:pairnorm} and \eqref{eq:U}. We have
$n_1=h'$ and $j=n_2+n_3$, so the powers of $\beta$ are $-2j+n_1+2n_2+3n_3=h'+n_3$.

Let $\cU$ be the set of directions of value at least $1-\eps$, one in each class, with the constant
function $1$ representing its class. By \cref{lem:sectors},
\begin{equation}\label{eq:decomp}
  W(Y,h)=\sum_{u\in\cU}\pair{\Pi_u(F^kL^h)}{Q_Y}+O(e^{-c_\eps n}).
\end{equation}

\subsection{One direction}
\begin{proposition}\label[proposition]{prop:onedirection}
Let $\delta\le\delta_0$ and $0\le h\le h_0$. For $u\in\cU$ let $\Sigma_{j,h'}(u)$ be the sum of $|\cL|$ over the lists with
given $j,h'$ and $q\le\alpha s$. If $j+h'\ge1$, then
\begin{equation}\label{eq:Sigma}
  \Sigma_{j,h'}(u)\le C2^{-j}n^{-h'/2}e^{-n\tau/(8d)}|\E u|^{h-h'} .
\end{equation}
Consequently
\begin{equation}\label{eq:onedirection}
  |\pair{\Pi_u(F^kL^h)}{Q_Y}|\le C\,e^{-n\tau/(8d)}\big(n^{-1/2}+|\E u|\big)^h .
\end{equation}
\end{proposition}
\begin{proof}
There are at most $2^{dj+h}$ lists with given $j,h'$. We show that each of them satisfies
\begin{equation}\label{eq:listfinal}
  |\cL|\le C\,2^{-(d+2)j}\beta^{h'}e^{-n\tau/(8d)}|\E u|^{h-h'} .
\end{equation}
Since $\beta^{h'}\le(j+h_0)^{h_0/2}n^{-h'/2}$ and
$2^{dj}2^{-(d+2)j}(j+h_0)^{h_0/2}\le C2^{-j}$, this implies \eqref{eq:Sigma}. There are three cases.

If $N<G_0^2$, use \eqref{eq:C2} with $G=1$. Here $j$ and $C_2^N$ are bounded.

If $G_0^6\xi>1$, use \eqref{eq:C2} with $G=1$ again. We have
$\vartheta\ge\xi\beta>G_0^{-6}\beta$, and since $n\beta=N/\beta\ge N/\sqrt\alpha$,
\[
   n\tau+y_0\ge n\vartheta>\frac N{G_0^6\sqrt\alpha} .
\]
By the choice of $\alpha$ we get $e^{-n\tau/(8d)}\le C(2^{d+2}C_2)^{-N}$, which absorbs $C_2^N$.

In the remaining case $N\ge G_0^2$ and $G_0^6\xi\le1$. Then \eqref{eq:gaincond} holds for $G=G_0$, because
$\beta\le\sqrt\alpha$ and $\tau\le\eps$. Further $\beta\le G_0^{-6}\le G_0^{-2}$, so that
$\beta^{n_3}G_0^{-2n_2}\le G_0^{-2j}$ and
\[
  C_2^NG_0^{-2j}\le C_2^{h_0}(C_2G_0^{-2})^j\le C\,2^{-(d+2)j}.
\]
This proves \eqref{eq:listfinal} in all cases.

There is one list with $N=0$. It contributes
$\lambda^k(\E u)^h\pair{A^s}{Q_Y}=\lambda^k(\E u)^h\prod_{x\notin Y}\ov u(x)$, where the product has modulus at most
$e^{y_0/2}$ and $\lambda^k\le Ce^{-n\tau/(2d)}$. Summing \eqref{eq:Sigma} over $j$ and $h'\le h$ proves
\eqref{eq:onedirection}.
\end{proof}

\subsection{The constant direction}
For $u=1$ we have $\tau=0$, $\E u=1$ and $L=A$, as $\E_xW_x=0$. Thus only lists with $h'=0$ occur, and $N=j$. The
list with $j=0$ contributes
\[
  \pair{L^s}{Q_Y}=1 ,
\]
by \cref{lem:word} with $q=0$. We show that the other lists contribute
\begin{equation}\label{eq:constant}
  O(\delta)+o(1),
\end{equation}
where the $o(1)$ depends only on $n$ and the data.

Consider first the lists with at least one row of length at least three. For fixed $j$, \eqref{eq:C2} with $G=1$ bounds their sum by
$2^{dj}C_2^j\sqrt{j/n}$, which tends to zero. By \eqref{eq:Sigma} with $h'=0$ the sum over the lists with given $j$ is at most
$C2^{-j}$ for all $n$. So the sum over all $j$ tends to zero by dominated convergence, uniformly.

There remain the lists of $j\ge1$ rows with two places. By \cref{lem:pairnorm} the row measures are at most $\delta U_2$.
Apply \cref{lem:exposure} with $G=1$ to the measures $U_2$ and multiply by $\delta^j$. With \eqref{eq:listbound} each such list satisfies
$|\cL|\le(C\delta)^j$. The number of these lists is $\binom d2^j$. If $\delta_0$ is small, the sum over $j\ge1$
is at most $C\delta$. This proves \eqref{eq:constant}.

\subsection{The other directions}
Let $h\ge\hs$. By \eqref{eq:onedirection} and \cref{prop:number}(a), the directions
$u\in\cU\setminus\{1\}$ with $\tau>L_0(\log n)/n$ contribute at most
$Cn^{r+1}n^{-L_0/(8d)}=C/n$ to \eqref{eq:decomp}. By \cref{prop:number}(b) there are at most
$2n^r$ other directions, and for these $|\E u|\le C\rho_n^{1/(2r)}$ by
\cref{lem:corr}, with $\eps$ there equal to $L_0(\log n)/n\le\rho_n$. Since also $n^{-1/2}\le\rho_n^{1/(2r)}$, they contribute at most
\begin{equation}\label{eq:finalsum}
   Cn^r\rho_n^{h/(2r)}=C\,n^{r-h/(2r)}(\log n)^{h/r}
\end{equation}
in total. As $h\ge2r^2+1$ the exponent of $n$ is at most $-1/(2r)$, and \eqref{eq:finalsum} tends to zero. Together
with \eqref{eq:decomp} and \eqref{eq:constant} this gives $|W(Y,h)-1|\le C\delta+e_n$, where $e_n\to0$ depends
only on $n$ and the data. Indeed every estimate used above is uniform over the systems, the
admissible laws with $\delta\le\delta_0$, the sets $Y$ and the integers $h$ under consideration. This
completes the proof of \cref{thm:robust}, and \cref{thm:count} follows.\qed

The process of \cref{sec:removal} also needs a cruder bound one point below the threshold.

\begin{lemma}\label[lemma]{lem:below}
In \cref{thm:robust} replace the condition $\hs\le h\le h_0$ by $0\le h\le h_0$. With suitable
$\delta_0>0$, $C$ and $n_0$, depending only on $t,d,K,B,h_0,y_0$, we then have
\[
   0\le W(Y,h)\le C\big(1+n^{r}\rho_n^{h/(2r)}\big) .
\]
In particular $W(Y,h)\le C(\log n)^{2r}$ if $2r^2\le h\le h_0$.
\end{lemma}
\begin{proof}
The weights are nonnegative, so $W(Y,h)\ge0$ by \eqref{eq:W}. \Cref{lem:sectors,prop:onedirection} are stated for
$0\le h\le h_0$, and the estimate \eqref{eq:constant} of the constant direction does not involve $h$. Hence \eqref{eq:decomp}
still holds, the constant direction contributes $1+O(\delta)+o(1)$, the directions with $\tau>L_0(\log n)/n$ contribute at most
$C/n$, and the others at most \eqref{eq:finalsum}. In the proof of \cref{thm:robust} the condition $h\ge\hs$ was used
only to show that \eqref{eq:finalsum} tends to zero. This proves the first bound. As $\rho_n\le1$, for $h\ge2r^2$ we have
$n^r\rho_n^{h/(2r)}\le n^r\rho_n^r=(\log n)^{2r}$.
\end{proof}

\begin{remark}[Equal weights]\label[remark]{rem:equal}
For $p=p_0$, which is enough for \cref{thm:count}, the logarithms can be avoided. Let $u,u'$ be unit vectors with
$|F_0(u)|,|F_0(u')|\ge1-\tau$ and put $\theta=|\ip u{u'}|$. We may multiply $u$ and $u'$ by numbers of modulus one and suppose that
$F_0(u),F_0(u')>0$. In $L^2(p_0)$ the functions $\prod_{i\le r}u(x_i)$ and $\prod_{i>r}\ov u(x_i)$ have norm one, and the real part of
their inner product is at least $1-\tau$. So their distance is at most $\sqrt{2\tau}$. The same holds for $u'$. Passing from the first group of coordinates
to the second, we obtain
\[
   \theta^r\le\theta^t+2\sqrt{2\tau},\qquad\text{and so}\qquad \theta^{2r}\le32\tau\quad\text{if }\theta\le\tfrac12 .
\]
Let $\eps$ be small and $n$ large. For a direction $u\in\cU\setminus\{1\}$ of value $1-\tau$ we have $|\E u|\le\frac12$ by \cref{lem:corr}, hence
$|\E u|^{2r}\le32\tau$, and by \eqref{eq:onedirection} it contributes at most
\[
   C\,e^{-n\tau/(8d)}\big(n^{-1/2}+|\E u|\big)^h\le Cn^{-h/(2r)}
\]
to \eqref{eq:decomp}. If $\eps$ is small enough, we may take $\lambda=2^{-1/(8r)}$ in the proof of \cref{prop:number}(a). Then $\lambda^{-2m}\le(2n)^{1/(4r)}$, and
there are at most $Cn^{r+1/(4r)}$ directions in $\cU$. In total the directions other than $1$ contribute at most $Cn^{r+1/(4r)-h/(2r)}$, which tends to
zero for $h\ge2r^2+1$. Here no separation according to the size of $\tau$ is needed. For admissible laws the error
$\rho_n$ in (P5) prevents this, and \cref{lem:below} uses the bound $2n^r$ of \cref{prop:number}(b).
\end{remark}

\section{Removing random matchings}\label{sec:removal}

We prove \cref{thm:packing}. Fix a system $S(t,d,n)$ with block set $\cB$ and put $m_0=|\cB|$, so that
$D=dm_0/n$. Since $t\ge3$,
\begin{equation}\label{eq:Dsize}
   cn^2\le D\le n^{d} .
\end{equation}
Fix $0<\zeta<1$. Let $h$ be the integer in $[\hs,\hs+d-1]$ with $h\equiv n\pmod d$, let
$k=(n-h)/d$ and $J=\lfloor(1-\zeta)D\rfloor$. We shall remove $J$ matchings with $k$ blocks
one after the other. In this section constants depend on $t,d,\zeta$, and we put
$\mu_n=(\log n)^{2r}$.

If $\cB_i$ denotes the set of blocks that remain after $i$ steps, then for $0\le i\le J$
\begin{equation}\label{eq:sizes}
  |\cB_i|=m_i:=m_0-ik\ge\zeta m_0,\qquad
  D_i:=\frac{dm_i}n=D-i\Big(1-\frac hn\Big)\ge\zeta D .
\end{equation}
Indeed $Jk\le(1-\zeta)Dn/d=(1-\zeta)m_0$. Note also that
\begin{equation}\label{eq:stepsize}
   \frac k{m_0}\le\frac1D,\qquad \frac k{m_i}\le\frac1{\zeta D},\qquad \sum_{i<J}\frac k{m_i}\le\frac1\zeta .
\end{equation}
The number of blocks containing two given points is at most
$\lambda_2=\frac{d-1}{n-1}D$, in $\cB$ and therefore in every $\cB_i$.

Let $q_i$ be the law of a uniformly random ordered block of $\cB_i$ and
$\pi_i=c_nq_i+\ind_{I^c}U$ its completion. Thus $\pi_0=p_0$. We follow
three quantities. Let $\deg_i(x)$ be the number of blocks of $\cB_i$ through $x$, let $g_i$ be the density of two coordinates of
$\pi_i$ with respect to $U_2$, and put
\begin{gather*}
  a_i=\max_x\Big|\frac{\deg_i(x)}{D_i}-1\Big|,\\
  b_i=\max\Big(\max_{x,y}|g_i(x,y)-1|,\ \sup_{|f|\le1}\Big|\E_{\pi_i}\prod_lf(x_l)-\E_{p_0}\prod_lf(x_l)\Big|\Big).
\end{gather*}
Let $\eps_i=a_i+b_i$. Then $\eps_0=0$. We also follow (P5) for $\pi_i$, with the constant
\begin{equation}\label{eq:Bzeta}
  B_\zeta=8e^{8/\zeta} .
\end{equation}

\subsection{Weights with uniform marginals}
\begin{lemma}\label[lemma]{lem:balance}
There are $\eta_1>0$, $n_1$ and $C$, depending on $t,d,\zeta$, with the following property. Let $n\ge n_1$ and suppose that $\eps_i\le\eta_1$ and that
$\pi_i$ satisfies (P5) with the constant $B_\zeta$. Then there are
weights $w_e$, $e\in\cB_i$, with
\[
  \sum_{e\in\cB_i}w_e=m_i,\qquad |w_e-1|\le Ca_i,
\]
such that the law \eqref{eq:complete} defined by them, extended by $w_e=0$ on $\cB\setminus\cB_i$, is
$(2/\zeta,2B_\zeta,C\eps_i)$-admissible.
\end{lemma}
\begin{proof}
Let $Z$ be the space of real functions $z$ on $X$ with $\E z=0$, with the norm
$\norm z_\infty$. For $z\in Z$ let $q^z$ be the law with density proportional to
$\exp(\sum_lz(x_l))$ with respect to $q_i$, and define
\[
   \Lambda(z)(x)=n\,q^z(x_1=x)-1 ,
\]
which is an element of $Z$. Since $nq_i(x_1=x)=\deg_i(x)/D_i$, we have $\norm{\Lambda(0)}_\infty=a_i$. For
$v\in Z$, by symmetry,
\[
  D\Lambda(z)v(x)=n\,\E_{q^z}\Big[\ind_{\{x_1=x\}}\sum_{l=1}^dv(x_l)\Big]
        -n\,q^z(x_1=x)\,\E_{q^z}\sum_{l=1}^dv(x_l).
\]
Consider $z=0$. The term $l=1$ of the first sum is $v(x)+O(a_i\norm v_\infty)$. For $l\ge2$ we need the density $g'$ of
$(x_1,x_l)$ under $q_i$. It vanishes on the diagonal. Off the diagonal, $g_i=c_ng'+g''$, where
$g''$ is the part coming from $\ind_{I^c}U$, which is the same for $p_0$. For $p_0$ the density is one and $g'$ is replaced by
$n/(n-1)$. So $|g'-n/(n-1)|=|g_i-1|/c_n\le2b_i$ off the diagonal, and since $\E v=0$ the
term in question is $-v(x)/(n-1)+O(b_i\norm v_\infty)$. Finally $|\E_{q_i}v(x_l)|\le a_i\norm v_\infty$. Thus
\[
   \norm{D\Lambda(0)-I}_{\infty\to\infty}\le C(\eps_i+n^{-1}).
\]
For $\norm z_\infty\le1$ the density of $q^z$ with respect to $q_i$ is $1+O(\norm z_\infty)$ and
$nq_i(x_1=x)\le2$. Hence $\norm{D\Lambda(z)-D\Lambda(0)}_{\infty\to\infty}\le C\norm z_\infty$. If $\eta_1$
is small and $n_1$ large, then $\norm{D\Lambda(z)-I}_{\infty\to\infty}\le\frac12$ on the ball
$\norm z_\infty\le2a_i$. There the map $z\mapsto z-\Lambda(z)$ is a contraction with factor
$\frac12$, and it maps the ball into itself because $\norm{\Lambda(0)}_\infty=a_i$. Its fixed point
satisfies $\Lambda(z)=0$. We take $w_e=m_i\exp(\sum_{x\in e}z(x))/\sum_{e'\in\cB_i}\exp(\sum_{x\in e'}z(x))$.
Then $|w_e-1|\le Ca_i$.

Let $p=c_nq^z+\ind_{I^c}U$. The first coordinate of $q^z$ is uniform, and so is that of $p$, which is (P1).
On $I$ the ratio $p/p_0$ is $w_em_0/m_i\le(1+Ca_i)/\zeta\le2/\zeta$ on the blocks of $\cB_i$ and
zero elsewhere, and on $I^c$ it is one. This is (P2). Passing from $\pi_i$ to $p$ multiplies the part on $I$ by
$1+O(a_i)$. This changes the density of two coordinates by $O(a_i)$, since that density is
bounded for $\pi_i$, and the expectations in (P4) by $O(a_i)$. So (P3) and (P4) hold with $\delta=C\eps_i$. Finally
$p\ge\frac12\pi_i$, so that (P5) for $\pi_i$ with $B_\zeta$ implies (P5) for $p$ with $2B_\zeta$.
\end{proof}

\subsection{The process}
Let $\delta_0$ and $e_n$ be given by \cref{thm:robust} for
\begin{equation}\label{eq:datause}
   K=2/\zeta,\qquad B=2B_\zeta,\qquad h_0=\hs+d-1,\qquad y_0=d .
\end{equation}
Fix $\eta\in(0,\eta_1]$ small in terms of $\delta_0$ and the constants of \cref{thm:robust,lem:below,lem:balance} for these data. Note that
$B_\zeta$ was fixed before $\eta$. Let $n$ be large.

Suppose that $\cB_i$ has been defined, $i<J$. If $\eps_i>\eta$, or if $\pi_i$ does not satisfy (P5) with
the constant $B_\zeta$, we stop, and put $T=i$. Otherwise take the weights $w$ of \cref{lem:balance}. By
\cref{thm:robust}, $W(\varnothing,h)\ge\frac12$, so that there are matchings of $k$ blocks in $\cB_i$. Choose one of them,
$\cM_i$, with probability proportional to $\prod_{e\in\cM_i}w_e$, and let $\cB_{i+1}=\cB_i\setminus\cM_i$.
If we do not stop before step $J$, put $T=J$. Let $\Prob_i,\E_i$ denote conditional probability and expectation given
$\cB_0,\dots,\cB_i$.

\begin{lemma}\label[lemma]{lem:probs}
For $i<T$, every $e\in\cB_i$ and every $x\in X$,
\begin{equation}\label{eq:probs}
  \Prob_i(e\in\cM_i)=\frac k{m_i}\big(1+O(\eps_i+e_n)\big),\qquad
  \Prob_i(x\text{ is not covered by }\cM_i)\le\frac{C\mu_n}n .
\end{equation}
Moreover $\Prob_i(e\in\cM_i)\le2k/m_i$.
\end{lemma}
\begin{proof}
With \eqref{eq:W} and $|w|=m_i$, using $(n)_d(n-d)_{d(k-1)}=(n)_{dk}$,
\[
  \Prob_i(e\in\cM_i)=\frac{w_eM_{k-1}(w;e)}{M_k(w;\varnothing)}
    =\frac{k\,w_e}{m_i}\,\frac{W(e,h)}{W(\varnothing,h)} .
\]
Here $W(e,h)$ refers to $Y=e$ and $k-1$ blocks, so that there are again $n-d-d(k-1)=h$ free points. Similarly, as
$(n-1)_{dk}/(n)_{dk}=(n-dk)/n$,
\[
  \Prob_i(x\text{ is not covered})=\frac{M_k(w;\{x\})}{M_k(w;\varnothing)}
   =\frac hn\,\frac{W(\{x\},h-1)}{W(\varnothing,h)} .
\]
The same weights are used in the numerators and denominators. As $\hs\le h\le h_0$ and $|e|=d=y_0$, \cref{thm:robust}
applies to $W(e,h)$ and $W(\varnothing,h)$ with $\delta=C\eps_i$. Since $|w_e-1|\le Ca_i$, this gives the first
part of \eqref{eq:probs}. In $W(\{x\},h-1)$ the number $h-1$ of free points may be $\hs-1=2r^2$, which
\cref{thm:robust} does not allow. But \cref{lem:below} applies, again with $\delta=C\eps_i$, and bounds this term by $C\mu_n$.
As $h\le h_0$ and $W(\varnothing,h)\ge\frac12$, the second part follows. For $\eta$ small and $n$ large the last
assertion follows from the first one.
\end{proof}

\subsection{Drift and variance}
A \emph{test} is a function $f\colon X\to\C$ with $|f|\le1$. For a test $f$ put
$f(e)=\prod_{x\in e}f(x)$.

\begin{lemma}\label[lemma]{lem:drift}
Let $R_i$ be one of the quantities in the table. For $i<T$ its increment
$R_{i+1}-R_i$ has modulus at most the jump bound, its conditional expectation given $\cB_0,\dots,\cB_i$ has
modulus at most the drift bound, and its conditional second moment is at most the last entry.
\begin{center}
\begin{tabular}{lccc}
\toprule
quantity $R_i$ & jump & drift & second moment\\
\midrule
$\deg_i(x)/D_i$ & $C/D$ & $C(\eps_i+\mu_n/n)/D$ & $C/D^2$\\
$g_i(x,y)$, $x\ne y$ & $Cn/D$ & $C(\eps_i+e_n)/D$ & $Cn/D^2$\\
$\E_{\pi_i}\prod_lf(x_l)$ & $C/D$ & $C(\eps_i+e_n)/D$ & $C/D^2$\\
\bottomrule
\end{tabular}
\end{center}
\end{lemma}
\begin{proof}
Let $\chi$ be the indicator that $x$ is not covered by $\cM_i$. Then $\deg_{i+1}(x)=\deg_i(x)-1+\chi$ and
$D_{i+1}=D_i-(1-h/n)$. With $R_i=\deg_i(x)/D_i$,
\[
   R_{i+1}-R_i=\frac{(1-h/n)(R_i-1)+\chi-h/n}{D_{i+1}} ,
\]
and the first row follows from $|R_i-1|\le a_i\le\eta$, $D_{i+1}\ge\zeta D$ and $\E_i\chi\le C\mu_n/n$.

For $x\ne y$ let $\mathsf c_i$ be the number of blocks of $\cB_i$ containing $x$ and $y$, and $\chi$ the
indicator that $\cM_i$ contains such a block. There is at most one in $\cM_i$. By \cref{lem:probs}
$\E_i\chi=(k/m_i)\mathsf c_i(1+O(\eps_i+e_n))$. Since
$\mathsf c_i\le\lambda_2\le CD/n$ and $k/m_i\le C/D$, this is $O(1/n)$. Now
$g_i(x,y)=\frac{c_nn^2}{d(d-1)}\,\frac{\mathsf c_i}{m_i}+g''$, where $g''$ does not depend on $i$, and
\[
  \frac{\mathsf c_i-\chi}{m_{i+1}}-\frac{\mathsf c_i}{m_i}
     =\frac1{m_{i+1}}\Big(\frac k{m_i}\mathsf c_i-\chi\Big).
\]
As $n^2/m_{i+1}\le Cn/D$, the jump is at most $Cn/D$, the drift at most
$C(n/D)(1/n)(\eps_i+e_n)$, and the second moment at most $C(n/D)^2/n$.

For a test, $\E_{\pi_i}\prod_lf(x_l)=\frac{c_n}{m_i}\sum_{e\in\cB_i}f(e)+\text{const}$, and the increment is
\[
  \frac{c_n}{m_{i+1}}\Big(\frac k{m_i}\sum_{e\in\cB_i}f(e)-\sum_{e\in\cM_i}f(e)\Big).
\]
Its modulus is at most $2k/m_{i+1}\le C/D$. By \eqref{eq:probs} its conditional
expectation is at most $\frac1{m_{i+1}}\sum_{e\in\cB_i}\frac k{m_i}C(\eps_i+e_n)\le C(\eps_i+e_n)/D$.
\end{proof}

We use the following form of Freedman's inequality.

\begin{lemma}\label[lemma]{lem:freedman}
Let $\mathsf z_0,\dots,\mathsf z_{J-1}$ be real martingale differences for a filtration, with $|\mathsf z_i|\le b$ and
$\sum_i\E_i\mathsf z_i^2\le v$. For $s>0$
\[
  \Prob\Big(\max_{j\le J}\Big|\sum_{i<j}\mathsf z_i\Big|>s\Big)\le2\exp\Big(-\min\Big(\frac{s^2}{4v},\frac s{2b}\Big)\Big).
\]
\end{lemma}
\begin{proof}
Let $0<\theta\le1/b$. By $e^y\le1+y+y^2$ for $|y|\le1$, we have $\E_ie^{\theta\mathsf z_i}\le\exp(\theta^2\E_i\mathsf z_i^2)$. So
$\exp(\sum_{i<j}(\theta\mathsf z_i-\theta^2\E_i\mathsf z_i^2))$ is a supermartingale. Stopping it when the sum first exceeds $s$ shows that this happens with
probability at most $e^{-\theta s+\theta^2v}$. Take $\theta=\min(s/(2v),1/b)$, and treat $-\mathsf z_i$ in the same way.
\end{proof}

\begin{lemma}\label[lemma]{lem:concentration}
With probability $1-o(1)$, for all $j\le T$,
\begin{equation}\label{eq:gronwall}
   \eps_j\le C\Big(\frac1{\log n}+e_n\Big)+\frac CD\sum_{i<j}\eps_i .
\end{equation}
\end{lemma}
\begin{proof}
Freeze all quantities at time $T$, that is, let all increments with $i\ge T$ be zero. For each quantity $R_i$ in
\cref{lem:drift}, and its real and imaginary parts in the case of tests, apply \cref{lem:freedman} to the
increments minus their conditional expectations, with $s=1/\log n$. There are at most $D$ steps. For the points and the tests we may take $v=b=C/D$, and
the probability of a deviation larger than $s$ is at most $2\exp(-cD/(\log n)^2)$. For the pairs we take
$v=b=Cn/D$, and the probability is at most $2\exp(-cD/(n(\log n)^2))$.

By \eqref{eq:Dsize} the sum over the $n$ points and $n^2$ pairs tends to zero. For the tests,
choose a set of at most $(Cn^4)^n=e^{O(n\log n)}$ tests such that every test is within
$n^{-2}$ of one of them in the uniform norm. The sum over this set also tends to zero, because
$D/(\log n)^2\ge cn^2/(\log n)^2$. So with probability $1-o(1)$ all these deviations are at most $2/\log n$ at all times. Adding the drifts, we obtain the bound
\[
  \frac2{\log n}+\sum_{i<j}\frac{C(\eps_i+e_n+\mu_n/n)}D
\]
for the differences between the values at times $j$ and $0$ of all quantities in the table, for the
tests in the chosen set. For arbitrary tests add $2dn^{-2}$, by replacing the factors of the product one after
the other. The values at time $0$ are $1$, $1$ and $\E_{p_0}\prod_lf(x_l)$. On the diagonal $g_i=1$ by
\cref{lem:marginals}. Since there are at most $D$ steps and $\mu_n/n\le C/\log n$, this proves \eqref{eq:gronwall}.
\end{proof}

\subsection{Keeping the phase condition}
The error in \eqref{eq:gronwall} is too large to deduce (P5), which has an error of order
$(\log n)^2/n$. We only need a lower bound up to a constant factor, and this can be obtained directly.

\begin{lemma}\label[lemma]{lem:phases}
With probability $1-o(1)$, $\pi_j$ satisfies (P5) with the constant $B_\zeta$ for all $j\le T$.
\end{lemma}
\begin{proof}
For $z\colon X\to\C$ with $|z|=1$ put $f_z(e)=\frac14|\prod_{x\in e}z(x)-1|^2\in[0,1]$ and
\[
   S_i=S_i(z)=\frac1{m_0}\sum_{e\in\cB_i}f_z(e),
\]
frozen at time $T$. Let $R_i=S_i-S_{i+1}$. By \eqref{eq:stepsize} and \cref{lem:probs},
\[
   0\le R_i\le\frac k{m_0}\le\frac1D,\qquad \E_iR_i\le\frac{2k}{m_i}S_i .
\]
For $0\le\theta\le D$ we have $e^{\theta R_i}\le1+2\theta R_i$, hence
\[
  \E_ie^{-\theta S_{i+1}}\le e^{-\theta S_i}\Big(1+\frac{4\theta k}{m_i}S_i\Big)
      \le\exp\Big(-\theta\Big(1-\frac{4k}{m_i}\Big)S_i\Big).
\]
Fix $j\le J$, put $\theta_j=D$ and $\theta_i=\theta_{i+1}(1-4k/m_i)$ for $i<j$. For large $n$ we have $4k/m_i\le\frac12$, and
$1-y\ge e^{-2y}$ for $0\le y\le\frac12$. So by \eqref{eq:stepsize} $\theta_0\ge c_\zeta D$ with
$c_\zeta=e^{-8/\zeta}$. Iterating, $\E e^{-DS_j}\le e^{-c_\zeta DS_0}$, where $S_0$ is not random. By Markov's inequality
\[
   \Prob(S_j<c_\zeta S_0-v)\le e^{-Dv}\qquad(v>0).
\]
Take $v=\rho_n$, for which $Dv\ge cn(\log n)^2$. Consider a set of $e^{O(n\log n)}$ functions
$z$ such that every function of modulus one is within $n^{-2}$ of one of them. Since $J\le n^d$, with
probability $1-o(1)$ we have $S_j(z)\ge c_\zeta S_0(z)-\rho_n$ for all $z$ in this set and all $j$.
As $|f_z(e)-f_{z'}(e)|\le d\norm{z-z'}_\infty$, for all $z$ of modulus one
\[
    S_j(z)\ge c_\zeta S_0(z)-2\rho_n\qquad(j\le T).
\]
Let $\cR_z\ge0$ be the contribution of $I^c$ to $\E_{p_0}|\prod_lz(x_l)-1|^2$. It is the same for $\pi_j$. Therefore
\begin{align*}
  \E_{p_0}\Big|\prod_lz(x_l)-1\Big|^2&=4c_nS_0+\cR_z\le\frac{4c_n}{c_\zeta}(S_j+2\rho_n)+\cR_z\\
   &\le\frac1{c_\zeta}\Big(4c_n\frac{m_0}{m_j}S_j+\cR_z+8\rho_n\Big)
     \le\frac8{c_\zeta}\Big(\E_{\pi_j}\Big|\prod_lz(x_l)-1\Big|^2+\rho_n\Big).
\end{align*}
The constant is $B_\zeta$.
\end{proof}

\subsection{Conclusion}
On an event $\cE$ of probability $1-o(1)$ the conclusions of \cref{lem:concentration,lem:phases} hold. By
\eqref{eq:gronwall} and induction on $j$, using $J\le D$,
\begin{equation}\label{eq:smalldev}
   \eps_j\le C\Big(\frac1{\log n}+e_n\Big)\Big(1+\frac CD\Big)^j\le e_n',\qquad
   e_n':=C'\Big(\frac1{\log n}+e_n\Big)\to0\qquad(j\le T).
\end{equation}
For large $n$ we have $e_n'<\eta$. So on $\cE$ neither reason for stopping occurs, and $T=J$. In particular
the process can produce $\lfloor(1-\zeta)D\rfloor$ matchings of $k$ blocks without common blocks, each leaving
$h\le\hs+d-1=2r^2+d$ points. This holds for every fixed $\zeta>0$ when $n\ge n_0(\zeta)$, uniformly over
the systems. Letting $\zeta\to0$ slowly with $n$ proves \cref{thm:packing}.\qed

\section{Counting families of disjoint matchings}\label{sec:counting}

We prove \cref{thm:families}. Let $\ell=\lfloor\gamma D\rfloor$ and use the notation of
\cref{sec:removal} with $\zeta=1-\gamma$, so that $J=\ell$. Define, for $0\le i<\ell$,
\[
   Z_i=\frac{(n)_{dk}}{k!}\Big(\frac{m_i}{(n)_d}\Big)^k .
\]
By Stirling's formula, $(n)_{dk}=n!/h!$, $n-dk=h=O(1)$ and $(n)_d^k=n^{dk}e^{O(1)}$,
\begin{align}
  \log Z_i&=n\log n-n-k\log k+k+k\log m_i-dk\log n+O(\log n)\notag\\
     &=k\Big(\log\frac{m_i}k-(d-1)\Big)+O(\log n)
      =k\big(\log D_i-(d-1)\big)+O(\log n).              \label{eq:stirling}
\end{align}
The last step uses $m_i/k=D_i/(1-h/n)$. In this section $o(n)$ and $o(m_0)$ are uniform over the systems, and
constants depend on $t,d,\gamma$. Recall that $m_0=nD/d$.

\subsection{Lower bound}
Consider the sequences $(\cM_0,\dots,\cM_{\ell-1})$ produced by the process on the event $\cE$. For $i<\ell$ the weights
satisfy $|w_e-1|\le Ce_n'$ by \cref{lem:balance,eq:smalldev}. So the weight of a matching of $k$ blocks is at most
$e^{o(n)}$. Their total weight is $W(\varnothing,h)Z_i\ge\frac12Z_i$ by \eqref{eq:W}. Hence, given the past, the
conditional probability of any particular matching is at most $e^{o(n)}/Z_i$, with one deterministic $o(n)$ for all $i$.
Each sequence in $\cE$ thus has probability at most $e^{o(n\ell)}\prod_iZ_i^{-1}$. As
$\Prob(\cE)\ge\frac12$ and $n\ell=O(m_0)$, there are at least $e^{-o(m_0)}\prod_iZ_i$ such sequences. Each family of $\ell$
matchings arises from at most $\ell!$ sequences, and $\log\ell!\le D\log D=o(m_0)$ by \eqref{eq:Dsize}. Therefore
\begin{equation}\label{eq:lower}
   \log\cN\ge\sum_{i<\ell}\log Z_i-o(m_0) .
\end{equation}

\subsection{Upper bound}
Let $\cB_i\subseteq\cB$ be any subset with $m_i$ blocks. We claim that the number $M$ of its matchings with $k$ blocks
satisfies
\begin{equation}\label{eq:upperstep}
    \log M\le\log Z_i+o(n).
\end{equation}
This also follows from~\cite[Theorem~1.2]{DDK}. Here is a direct proof. We may suppose $M>0$. Choose one of these matchings uniformly and
then a uniformly random order $(f_1,\dots,f_k)$ of its blocks. The entropy of this sequence is $\log M+\log k!$. By the chain
rule it is at most the sum over $0\le j<k$ of the expected logarithm of the number of blocks of $\cB_i$ disjoint from
$f_1,\dots,f_j$. By Jensen's inequality we may take the logarithm of the expected number.

Condition on the matching, so that only its order is random. At most $hD$ blocks contain one of the $h$ uncovered points. At most
$k\binom d2\lambda_2=O(D)$ blocks have at least two points in common with one block of the matching. Every other block
meets exactly $d$ blocks of the matching. It is disjoint from $f_1,\dots,f_j$ with probability
$(k-j)_d/(k)_d\le(1-j/k)^d$. So the expected number is at most $m_i(1-j/k)^d+CD$. Since $D/m_i\le C/n$,
\[
  \log M+\log k!\le k\log m_i+\sum_{j=0}^{k-1}\log\Big(\Big(1-\frac jk\Big)^d+\frac Cn\Big).
\]
The function $\psi(x)=\log(x^d+C/n)$ is increasing on $[0,1]$ and $\psi(1)-\psi(0)=O(\log n)$. Hence the sum is at most
$k\int_0^1\psi+O(\log n)$. Moreover
\[
  \int_0^1\psi=-d+\int_0^1\log\Big(1+\frac C{nx^d}\Big)dx=-d+O(n^{-1/d}).
\]
We conclude that $\log M\le k\log m_i-dk-k\log k+k+o(n)$, which is \eqref{eq:upperstep} by \eqref{eq:stirling}.

Choosing the matchings of a family one after the other, we get
$\log\cN\le\sum_{i<\ell}\log Z_i+o(m_0)$.

\subsection{The sum}
By \eqref{eq:stirling} and $k/m_0=(1-h/n)/D$,
\[
  \frac1{m_0}\sum_{i<\ell}\log Z_i
   =\frac{1-h/n}D\sum_{i<\ell}\Big[\log D-(d-1)+\log\Big(1-\frac{(1-h/n)i}D\Big)\Big]+o(1).
\]
Here $\ell/D=\gamma+O(1/D)$ and $(\log D)/n\to0$, and the arguments of the last logarithm are at least $1-\gamma$. So
the right side is
\[
  \gamma\log D-(d-1)\gamma+\int_0^\gamma\log(1-x)\,dx+o(1)
   =\gamma\log D-d\gamma-(1-\gamma)\log(1-\gamma)+o(1).
\]
Together with the two bounds this proves \cref{thm:families}.\qed

\section{A few numerical values}\label{sec:numerics}

\Cref{thm:count} is asymptotic and gives no bound for the order from which it applies. For illustration
\cref{tab:values} compares its formula with the number $M_k$ of matchings in four systems with $d=t+2$, for which
$\hs=9$. The systems on $26$, $27$ and $28$ points are a system $S(5,7,28)$ invariant under
$\mathrm{PSL}(2,27)$, found by computer, and its successive derived systems. The system on $65$ points is the spherical geometry
$S(3,5,4^3+1)$. In each case the defining property of the system was checked by enumeration. The values are exact in the first three rows. The
last row is a Monte Carlo estimate from $845\,358$ samples, in which one matching with $13$ blocks, covering all points, was met by chance.

\begin{table}[ht]
\centering
\begin{tabular}{lrrrrrr}
\toprule
system & $|\cB|$ & $k$ & $h$ & $M_k$ & formula & ratio\\
\midrule
$S(3,5,26)$ & $260$ & $3$ & $11$ & $69\,056$ & $60\,173.7$ & $1.148$\\
$S(4,6,27)$ & $1\,170$ & $3$ & $9$ & $770\,562$ & $827\,388.5$ & $0.931$\\
$S(5,7,28)$ & $4\,680$ & $2$ & $14$ & $1\,088\,100$ & $1\,075\,475.1$ & $1.012$\\
$S(3,5,65)$ & $4\,368$ & $11$ & $10$ & & $6.93\cdot10^{17}$ & $1.076\pm0.001$\\
\bottomrule
\end{tabular}

\medskip
\caption{The number of matchings with $k$ blocks and the formula of \cref{thm:count}. The error in the last row is one standard error.}
\label{tab:values}
\end{table}

These systems are small and very symmetric. The values do not test the uniformity in \cref{thm:count}, nor do they
support any particular threshold for $h$.

\section{Questions}\label{sec:questions}

\begin{question}
Is the lower bound $h\ge2r^2+1$ in \cref{thm:count} necessary? Does
$|\E u|\le n^{-1/2+o(1)}$ hold for every non-constant direction with $\tau=O(\log n/n)$?
\end{question}
As explained in \cref{sec:threshold}, a positive answer to the second question would reduce $2r^2+1$ to $2r+1$. Our proof
gives this bound only for $r=1$. A better bound for the number of directions would also help. We use only that
one contraction into a space of dimension $n^r$ almost preserves the norm of their long tensor powers.

\begin{question}
What happens for $t=2$, $d\ge4$, and for $3\le t\le d/2$?
\end{question}
As far as we know, part (i) of Conjecture~A is open in these cases. The assumption $t\ge3$ is used mainly in three places. In \cref{lem:stationary}(c)
two coordinates have bounded joint density when a third one is given. In \cref{lem:exposure} a row with at least three letters gains
three factors $\beta$, and for $t=2$ it would gain only two, which is just the cost of the row. Finally $D\ge cn^2$ in \eqref{eq:Dsize} is needed for the union bounds of
\cref{sec:removal}. The assumption $d<2t$ is used four times. It gives the flattening of
\cref{sec:laws}, the conditional bound \eqref{eq:cond}, the decay of correlations in \cref{lem:corr}, and the growth of
the tensor powers in \cref{lem:few}. If $d>2t$ the constant function is no longer near the maximum of $F_0$. The
normalized indicator of a single block $e$, which is $\sqrt{n/d}$ on $e$, satisfies
$F_0\ge cn^{d/2-t}\to\infty$. So a different argument is needed for functions concentrated on few points.

\begin{question}
Can the last $o(D)$ matchings be found? That is, does every $S(t,d,n)$ with $3\le t<d<2t$ have
chromatic index $D+O(D/n)$?
\end{question}
This is part (ii) of Conjecture~A in our range. The process of \cref{sec:removal} reaches any fixed proportion of
the blocks, and then some proportion tending to one at a rate that we did not compute.

\leansection

\emph{Numerical tests.} Some identities and elementary
inequalities were tested by short computations, among them the formula of \cref{lem:word}, the
estimates of exponents in the proof of \cref{lem:exposure}, and the lower bound for $\norm{s_m}$ in the proof of \cref{lem:few} in
systems $S(3,4,8)$ and $S(3,5,17)$. These tests are not part of the proofs.

\section*{Use of artificial intelligence}
The author directed the project and selected the questions.
Astra 6.3, used through Codex, supplied the ideas and
the first version of the proofs. Claude Opus 5.6 (Anthropic), used through Claude Code, reviewed these proofs, supplied
the missing details and some simplifications, wrote the manuscript, and wrote the formal proofs that are new here. Separate sessions of both models were used for
reviews of the first version and for the search of the literature. No independent expert has reviewed the paper.


\begin{thebibliography}{99}

\bibitem{BCF}
Q. Bao, Y. Chen and L. Fan,
\emph{Resolvability of random Steiner triple systems},
\arxiv{2612.30939v1}, 2026.

\bibitem{Brouwer}
A. E. Brouwer,
\emph{On the size of a maximum transversal in a Steiner triple system},
Canad. J. Math. \textbf{33} (1981), 1202--1204.
\doi{10.4153/CJM-1981-090-7}.

\bibitem{DDK}
T. Dai, A. Divoux and T. Kelly,
\emph{Entropy bounds for perfect matchings in bipartite hypergraphs},
Electron. J. Combin. \textbf{33}(2) (2026), P2.20.
\doi{10.37236/14339}. Numbering from \arxiv{2506.17652v2}.

\bibitem{FK}
A. Ferber and M. Kwan,
\emph{Almost all Steiner triple systems are almost resolvable},
Forum Math. Sigma \textbf{8} (2020), e39.
\doi{10.1017/fms.2020.29}.

\bibitem{GK}
S. Gould and T. Kelly,
\emph{Advancing the R\"odl nibble: New bounds on matchings and the
list chromatic index of hypergraphs}, \arxiv{2511.11375v1}, 2025.

\bibitem{HZ}
J. Hou and Y. Zhang,
\emph{Resolutions of random designs and regular hypergraphs},
\arxiv{2612.35504v1}, 2026.

\bibitem{KKMO}
D. Y. Kang, D. K\"uhn, A. Methuku and D. Osthus,
\emph{New bounds on the size of nearly perfect matchings in almost
regular hypergraphs}, J. Lond. Math. Soc. (2) \textbf{108} (2023),
1701--1746. \doi{10.1112/jlms.12792}. See also \arxiv{2010.04183v2}.

\bibitem{Keevash}
P. Keevash, \emph{The existence of designs},
\arxiv{1401.3665v4}, 2024.

\bibitem{Kelly}
T. Kelly, \emph{Nibble methods in graph theory},
to appear in \emph{Topics in Probabilistic Graph Theory}
(L. W. Beineke, C. McDiarmid and R. J. Wilson, eds.), Cambridge University Press, 2027. We cite the
\href{https://tomkelly.math.gatech.edu/notes/nibble-chapter-expanded.pdf}{expanded version}
on the author's web page (39 pages, file dated November 29, 2026), where Conjecture~A is on p.~25.

\bibitem{Mont}
R. Montgomery, \emph{A proof of the Ryser--Brualdi--Stein conjecture
for large even $n$}, \arxiv{2310.19779v1}, 2023.

\bibitem{PS}
N. Pippenger and J. Spencer,
\emph{Asymptotic behavior of the chromatic index for hypergraphs},
J. Combin. Theory Ser. A \textbf{51} (1989), 24--42.
\doi{10.1016/0097-3165(89)90074-5}.

\bibitem{TZ}
Y. Tang and Y. Zhao,
\emph{Counting near-spanning matchings in Latin squares and Steiner triple systems},
\arxiv{2609.11006v2}, 2026.

\bibitem{Vine}
E. Vine,
\emph{Counting partial transversals in Latin squares and matchings in Steiner triple systems},
Zenodo, 2026. \doi{10.5281/zenodo.25770847}.

\bibitem{VineS}
E. Vine,
\emph{Large matchings in Steiner systems of codimension one},
Zenodo, 2026. \doi{10.5281/zenodo.25791386}.

\end{thebibliography}
\end{document}